\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=160mm,height=240mm,centering]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,90,220}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\newcommand{\repo}{https://github.com/alonamit1729/planar-distance-sets}
\newcommand{\reporef}{main}
\newcommand{\gfile}[2]{\href{\repo/blob/\reporef/#1}{\texttt{#2}}}
\newcommand{\gdir}[2]{\href{\repo/tree/\reporef/#1}{\texttt{#2}}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ncE}{\mathbb E}
\newcommand{\cO}{\mathcal O}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\fM}{\mathfrak M}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fe}{\mathfrak e}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fQ}{\mathfrak Q}
\newcommand{\fB}{\mathfrak B}
\newcommand{\fT}{\mathfrak T}
\newcommand{\tP}{\tau\mathfrak P}
\newcommand{\bQ}{\boldsymbol{\mathcal Q}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vk}{\varkappa}
\newcommand{\sy}{\mathsf y}
\newcommand{\sK}{\mathsf K}
\newcommand{\sB}{\mathsf B}
\newcommand{\sa}{\mathsf a}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\cC}{\mathcal C}
\newcommand{\fJ}{\mathfrak J}
\newcommand{\bN}{\mathbf N}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\pos}{\operatorname{pos}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\KR}{K_{\R}}
\newcommand{\FR}{F_{\R}}
\title{Lattice points on almost all circles\\ against additive characters}
\author{Alon Amit}
\date{21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We ask how the lattice points on a circle $x^2+y^2=n$ correlate with an additive
character. Let $\Phi_n$ be the set of
$d\in\Z[i]$ with $|d|^2=n$, $r(n)=|\Phi_n|$, and
$S_n(\theta)=\sum_{d\in\Phi_n}e(\re(\theta\conj d))$ for $\theta\in\C$. We prove that for
every $\eps>0$ there are $Q$ and $K$ such that, for all large $X$ and every $\theta$
that is not within $K/\sqrt X$ of a Gaussian rational of height at most $Q$, all but a
proportion $\eps$ of the integers $n\le X$ that are sums of two squares satisfy
$|S_n(\theta)|\le\eps\,r(n)$. Both exclusions and the exceptional set are necessary.
Earlier results of this kind, going back to K\'atai and K\"ornyei and to Erd\H{o}s and
Hall, concern the angles of the lattice points, that is, Hecke characters; the
statement here is about additive characters, with the major and minor arcs of the
circle method in place of the condition that a Hecke character be nontrivial. The same
holds for the Eisenstein integers, and, with fibre sums taken modulo the relative units
and truncated to a box, for the relative norms of a fractional ideal of any number field
$K\subset\C$ that is stable under complex conjugation and not real, uniformly in the
shape of the box. The proof uses the fundamental lemma of sieve theory, a factorisation
of the norm into a bounded window part and the rest, and sums of type~I only.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The Gaussian integers}

Let $\cO=\Z[i]$, $N(z)=|z|^2$, and let $\cN=\{N(z):z\in\cO,\ z\ne0\}$ be the set of sums
of two squares. For $n\in\cN$ let
\[
  \Phi_n=\{d\in\cO:\ N(d)=n\},\qquad r(n)=|\Phi_n|,\qquad
  S_n(\theta)=\sum_{d\in\Phi_n}e\bigl(\ip\theta d\bigr)\quad(\theta\in\C),
\]
where $e(t)=e^{2\pi it}$ and $\ip\theta z=\re(\theta\conj z)$ is the real scalar product
of $\C=\R^2$. Thus $\Phi_n$ is the set of lattice points on the circle of radius
$\sqrt n$, and $S_n$ is the Fourier transform of the counting measure on it, a
trigonometric polynomial on the torus $\C/\cO$ with $|S_n|\le r(n)=S_n(0)$. By Landau's
theorem \cite{landau}, $\cN(X):=\#\{n\le X:n\in\cN\}\sim b\,X/\sqrt{\log X}$ with
$b=0.76422\ldots$.

For $Q,K\ge1$ and $X\ge1$ the \emph{major arcs} are
\[
  \fM(Q,K;X)=\Bigl\{\theta\in\C:\ \Bigl|\theta-\frac aq\Bigr|\le\frac{K}{\sqrt X}\ \text{for some }
  a,q\in\cO,\ 0<N(q)\le Q\Bigr\}.
\]
The height of a Gaussian rational is the norm of its denominator. The set
$\fM(Q,K;X)$ is invariant under translation by $\cO$.

\begin{theorem}\label{thm:introE}
For every $\eps>0$ there are $Q$, $K$ and $X_0$ such that for all $X\ge X_0$ and all
$\theta\in\C\setminus\fM(Q,K;X)$,
\[
  \sum_{\substack{n\le X\\ n\in\cN}}\frac{|S_n(\theta)|}{r(n)}\ \le\ \eps\,\cN(X).
\]
\end{theorem}

In words: for every frequency that is not within $K/\sqrt X$ of a Gaussian rational of
height at most $Q$, the lattice points on almost every circle of squared radius at most
$X$ are equidistributed against the additive character of that frequency. Equivalently
(Remark~\ref{ds:rem:Enecessary}), off the major arcs all but $\sqrt\eps\,\cN(X)$ of the
norms $n\le X$ have $|S_n(\theta)|\le\sqrt\eps\,r(n)$. The parameters $Q$ and $K$ depend
on $\eps$ only, effectively, and are at most $\exp(\eps^{-C})$.

All three restrictions are needed (Remark~\ref{ds:rem:Enecessary}). At a Gaussian
rational $\theta=a/q$ the ratio $S_n(\theta)/r(n)$ is, for typical $n$, a normalised
complete exponential sum over the classes of norm $n$ modulo $q$, which need not be
small: for $\theta=1/(1-2i)$, which has height $5$, it equals $\frac38$ for every $n$
divisible by $5$ exactly once. For $|\theta|\le K/\sqrt X$ it is close to the Bessel
value $J_0(2\pi|\theta|\sqrt n)$. And an exceptional set of radii cannot be avoided,
since circles with few lattice points carry no cancellation.

We treat the theorem in the generality of the relative norms of any number field that
is stable under complex conjugation, and in a form that does not refer to distances. Its
application to distinct distances in dense subsets of the lattice is in \cite{amit-ar},
which uses it.

\subsection{Relation to earlier work}

\emph{Angles.} The angular distribution of the lattice points on almost all circles
was studied by K\'atai and K\"ornyei \cite{katai-kornyei}, who proved that for every
$\gamma<\log\pi/\log2-1$ the discrepancy of the angles of $\Phi_n$ is at most
$r(n)^{1-\gamma}$ for all but $o(\cN(X))$ of the $n\le X$, and by Erd\H{o}s and Hall
\cite{erdos-hall}, who obtained the bound $r(n)(\log X)^{-\frac12\log\frac\pi2+\eps}$ for
almost all $n\le X$ all of whose prime factors are $\equiv1\pmod4$, together with bounds for
the largest and smallest gaps between consecutive angles.
Fainsilber, Kurlberg and Wennberg \cite[Proposition~6]{fkw} bounded the mean of the
sums $\sum_{d\in\Phi_n}(d/|d|)^k$ over $n\le X$ for discrete velocity models of the
Boltzmann equation, and Dias \cite{dias} extended the theorem of Erd\H{o}s and Hall to
the integral ideal numbers of an imaginary quadratic field. These are statements about
Hecke characters $d\mapsto(d/|d|)^k$. On the scale of the circle they govern the major
arc at $q=1$: for $|\theta|\le K/\sqrt X$ the character $e(\ip\theta d)$ is a function
of the angle of $d$ on the circle of radius $\sqrt n\le\sqrt X$ whose Fourier
coefficients in the angle are, up to a bounded number of terms, Bessel values. For
$|\theta|\sqrt X$ large, or $\theta$ far from every rational of small height, the
angular frequencies involved are unbounded, and the angular results say nothing
(Remark~\ref{ds:rem:Enecessary}(4)).

\emph{Multiplicative functions.} A theorem of Daboussi says that
$\sum_{n\le x}f(n)e(n\alpha)=o(x)$ uniformly over multiplicative $f$ with $|f|\le1$, for
every irrational $\alpha$; Bassily, De~Koninck and K\'atai \cite{bdk} proved the
analogue for multiplicative functions on $\Z[i]$ and additive characters with an
irrational coordinate, and the orthogonality criterion of Daboussi and K\'atai
\cite{katai} and of Bourgain, Sarnak and Ziegler \cite{bsz} has been extended to number
fields \cite{sun,fkm}. Theorem~\ref{thm:introE} is of a different shape: it bounds an
$\ell^1$ norm over the radius, $\sum_n|S_n(\theta)|/r(n)$, which by duality is the
supremum of $\sum_y c(N(y))\,e(\ip\theta y)/r(N(y))$ over all functions $c$ with
$|c|\le1$, not only multiplicative ones. Its proof follows the same general pattern
(a factorisation that separates a few primes from the rest, and the Cauchy--Schwarz
inequality) and belongs to this family of arguments. We did not find
Theorem~\ref{thm:introE} or its consequence for almost all circles stated in the
literature.

\emph{Second moments.} A natural first attempt is to bound
$\sum_{n\le X}|S_n(\theta)|^2/r(n)^2$. In it the integers with very many representations
dominate, and one is led to exponential sums with a multiplicative weight of mean
$(\log X)^{-3/4}$, for which the available bounds need denominators larger than a power
of $\log X$. The proof below avoids this by taking out of $n$ only a bounded part.

\subsection{Number fields}\label{sec:intro-fields}

Let $K\subset\C$ be a number field with $\conj K=K$ and $K\not\subset\R$; $\tau$ is the
restriction of complex conjugation, $F=K\cap\R$ its fixed field, $N=N_{K/F}$,
$N(z)=z\,\tau z$, and $g=[F:\Q]$. Section~\ref{nc:sec:not} sets up the language: the places of $F$ are \emph{Euclidean}, \emph{Lorentzian} or
\emph{complex} according as $K\otimes_FF_\rho$ is $\C$, $\R\times\R$ or $\C\times\C$, with
numbers $e\ge1$, $l$, $s$; the field is CM exactly when $l=s=0$. For a fractional ideal
$\fa$ of $K$, radii $R=(R_\sigma)_\sigma$ indexed by the places $\sigma$ of $K$ and the box
$\sB(R)=\{w\in\KR:|w_\sigma|\le R_\sigma\ \forall\sigma\}$ in $\KR=K\otimes_\Q\R$, the
\emph{model set} is $M(\fa,R)=\fa\cap\sB(R)$, viewed in the plane through the inclusion
$K\subset\C$. The relative norms $\nu=N(d)$ of its differences are the squared
distances of the model set, and the fibres are
\[
  \Phi_\nu=\{d\in\fa:\ N(d)=\nu\}.
\]
When $K$ is not CM the group $U^1$ of units of norm $1$ is infinite and acts on each
fibre with finitely many orbits, $r_*(\nu)$ of them. The fibre sum is truncated to a box,
\[
  S^R_\nu(\theta)=\sum_{d\in\Phi_\nu\cap\sB(3R)}e(\ip\theta d),\qquad\theta\in\KR,
\]
with the trace pairing $\ip\theta z=\Tr_{\KR/\R}(\theta z)$, and normalised by
$r_*(\nu)$. The norms are restricted to \emph{types} $t_R(\nu)$, the vector of the
archimedean absolute values of $\nu$ relative to the box, that lie in a compact set
$\fT_9^{\eta_0}$ bounded away from $0$ at the places that are not Euclidean. The major
arcs $\fM_\fa(Q,\sK;R)$ require closeness to an element $t\in K$ with
$N\ff_\fa(t)\le Q$ at every archimedean place, on the scale $\sK/R_\sigma$. The precise
definitions are in Section~\ref{nc:sec:not}.

\begin{theorem}\label{thm:introgeneral}
Let $K\subset\C$ be a number field that is stable under complex conjugation and not
real, of any signature $(e,l,s)$, and let $\fa$ be a fractional ideal of $K$. For every
$\eps>0$ and $\eta_0\in(0,1)$ there are $Q,\sK\ge1$ and $x_0$, depending on $K$, $\fa$,
$\eps$ and $\eta_0$ only, such that for all radii $R$ with $x=x(R)\ge x_0$ and all
$\theta\in\KR\setminus\fM_\fa(Q,\sK;R)$
\[
  \sum_{\nu\in\cN_\fa,\ t_R(\nu)\in\fT_9^{\eta_0}}\frac{|S^R_\nu(\theta)|}{r_*(\nu)}\ \le\
  \eps\,\frac{x}{\sqrt{\log x}} .
\]
\end{theorem}

This is Theorem~\ref{nc:thm:E} below. No condition is put on the shape of the box. The
number of norms $\nu$ with $t_R(\nu)\in\fT_9$ is at most $C\,x/\sqrt{\log x}$
(Lemma~\ref{nc:lem:count}), and it is of that order, so the theorem says again that
for almost all of these norms the normalised fibre sum is small. For a CM field
$U^1=\mu_K$ is finite, $r_*(\nu)=r(\nu)/w_K$, the condition on types only says that
$\nu$ lies in the box $\{0<\sigma_j\nu\le9R_j^2\}$, and the fibres of such $\nu$ lie in
$\sB(3R)$, so no truncation takes place (Corollary~\ref{cor:CM}). For $\Z[i]$ and
$\Z[\omega]$ this recovers Theorem~\ref{thm:introE} and its analogue
(Section~\ref{sec:eis}).

The normalisation by $x/\sqrt{\log x}$, and not by the number of norms in the box, is
deliberate: the upper bound for that number comes from the sieve
(Lemma~\ref{nc:lem:count}), and the theorem uses no asymptotic count of norms.

\subsection{Method}

Fix a \emph{window} $\cW$, a set of split primes in a range $[P_1,P_2]$ with large
reciprocal sum $\vk$, and write $\nu=\nu_1\nu_2$ with $\nu_1$ the part of $\nu$ at the
window. The fibre factorises: $\Phi_\nu$ is the set of products $xy$ with $x$ in the
fibre of $\nu_1$, a set of about $2^{\omega(\nu_1)}$ elements, and $y$ in the fibre of
$\nu_2$. For typical $\nu$ the window part has about $\vk$ prime factors, and the
Cauchy--Schwarz inequality reduces the theorem to the mean square of
$G_m(\theta\conj y)=S_m(\theta\conj y)/r(m)$ over $y$, weighted by $1/r(N(y))$. Expanding
the square gives exponential sums $\sum_y e(\ip{\theta\conj b}y)$ with $b=x-x'$ in a
finite set that depends on the window only. The weight $1/r(N(y))$ is majorised, with
an absolute constant, by the indicator of a random sifted set, and the exponential sums
over sifted integers are bounded by the fundamental lemma of the sieve, with sums of
type~I for large denominators and an explicit computation in residue classes for small
ones (Lemma~\ref{ds:lem:R}). The diagonal $b=0$ contributes $1/r(m)\le2^{-\vk/4}$, and
the off-diagonal terms are small because $\theta\conj b$ is off the major arcs of the
smaller problem whenever $\theta$ is off the major arcs of the original one. The
parameters are chosen in the order: sieve level, then the window, then $Q,K$.

For fields that are not CM three steps are new: the fibre is infinite and is counted by
orbits with reduced representatives, so that the conjugates of the window factors are
controlled by the window alone; the number of norms is bounded by a counting lemma
instead of an asymptotic formula; and after the square is expanded the sum runs over
the intersection of two boxes, which is again a box.

\subsection{Organisation}

Section~\ref{sec:gauss} proves Theorem~\ref{thm:introE}, and Section~\ref{sec:eis} lists
the changes for $\Z[\omega]$. These two sections are self-contained and contain the
whole argument in its simplest form. Sections~\ref{nc:sec:not} to~\ref{nc:sec:E} prove
Theorem~\ref{thm:introgeneral}: notation and the cited theorems
(Section~\ref{nc:sec:not}), the algebra of the fibres (Section~\ref{nc:sec:alg}), a sieve
for split primes and exponential sums over sifted ideal lattices in boxes
(Section~\ref{nc:sec:sieve}), and the proof (Section~\ref{nc:sec:E}).
Section~\ref{sec:open} discusses effectivity and open questions, and
Section~\ref{sec:num} the numerical checks.

\section{The Gaussian integers}\label{sec:gauss}

\subsection{Notation and classical facts}

In this section and the next $\cO=\Z[i]$. We identify $\C$ with $\R^2$ and use the real
scalar product $\ip\theta z=\re(\theta\conj z)$, for which $\cO$ is its own dual
lattice: $\ip\theta z\in\Z$ for all $z\in\cO$ if and only if $\theta\in\cO$. Note that
$\ip{\theta}{xy}=\ip{\theta\conj y}{x}$ for $x,y\in\C$. The function $S_n$ is real and
even, because $\Phi_n=-\Phi_n$, and $\cO$-periodic. We do not require $a$ and $q$ to be
coprime in the definition of $\fM(Q,K;X)$.

We shall use the following standard facts about $\cO=\Z[i]$. A rational prime $p$ is
\emph{split} if $p\equiv1\pmod4$; then $p=\varpi_p\conj\varpi_p$ with two nonassociate
primes. It is \emph{inert} if $p\equiv3\pmod4$, and $2=-i(1+i)^2$ is ramified. An integer
$n\ge1$ lies in $\cN$ if and only if every inert prime divides it to an even power, and
then
\begin{equation}\label{ds:eq:rn}
r(n)=4\prod_{p\ \mathrm{split}}\bigl(v_p(n)+1\bigr)\ \ge\ 4\cdot2^{\omega_s(n)},
\end{equation}
where $\omega_s(n)$ is the number of split primes dividing $n$. The indicator function of
$\cN$ is multiplicative. By Landau's theorem \cite{landau} there is an absolute constant $C$ with
\begin{equation}\label{ds:eq:Nbounds}
\tfrac14\,\frac{X}{\sqrt{\log X}}\le\cN(X)\le C\,\frac{X}{\sqrt{\log X}}\quad(X\ge X_1),\qquad
\cN(tX)\sim t\,\cN(X)\quad(X\to\infty,\ t>0\text{ fixed}),
\end{equation}
for an absolute constant $X_1$, and the upper bound holds for all $X\ge2$. We also use
Mertens' theorem for the progression $1$ modulo $4$:
$\sum_{p\le x,\ p\equiv1\,(4)}1/p=\frac12\log\log x+O(1)$.

\begin{lemma}[A consequence of the Halberstam--Richert inequality]\label{ds:lem:HR}
There is an absolute constant $C_1$ with the following property. Let $\cP$ be a set of
split primes and $0\le y\le2$. Let $\omega_{\cP}(n)$ be the number of primes of $\cP$ that
divide $n$, and $\omega^*_{\cP}(n)$ the number of primes of $\cP$ that divide $n$ exactly
once. Then for all $X\ge2$,
\[
\sum_{\substack{n\le X\\ n\in\cN}}y^{\omega_{\cP}(n)}\le C_1\,\cN(X)\prod_{\substack{p\in\cP\\ p\le X}}\Bigl(1-\frac{1-y}{p}\Bigr),
\qquad
\sum_{\substack{n\le X\\ n\in\cN}}2^{-\omega^*_{\cP}(n)}\le C_1\,\cN(X)\prod_{\substack{p\in\cP\\ p\le X}}\Bigl(1-\frac{1}{2p}+\frac1{2p^2}\Bigr).
\]
\end{lemma}

\begin{proof}
We use the following form of the inequality of Halberstam and Richert
\cite[Theorem~01]{hall-tenenbaum}: if $f\ge0$ is multiplicative,
$\sum_{p\le y}f(p)\log p\le Ay$ for all $y\ge0$, and
$\sum_p\sum_{\nu\ge2}f(p^\nu)\log(p^\nu)/p^\nu\le B$, then
$\sum_{n\le x}f(n)\le(A+B+1)\frac{x}{\log x}\sum_{n\le x}f(n)/n$ for $x>1$. Both functions
$f$ in the lemma are multiplicative with $0\le f\le2$ on prime powers, so the hypotheses
hold with absolute $A$ and $B$, and
$\sum_{n\le x}f(n)/n\le\prod_{p\le x}\sum_{\nu\ge0}f(p^\nu)p^{-\nu}$. The Euler factors are:
$2$ at $p=2$; $(1-p^{-2})^{-1}$ at an inert prime; $(1-1/p)^{-1}$ at a split prime not in
$\cP$; at $p\in\cP$, $1+y/(p-1)=(1-1/p)^{-1}(1-(1-y)/p)$ for the first function and
$(1-1/p)^{-1}-1/(2p)=(1-1/p)^{-1}(1-\frac1{2p}+\frac1{2p^2})$ for the second. By
Mertens' theorem $\prod_{p\le x\ \mathrm{split}}(1-1/p)^{-1}\ll\sqrt{\log x}$, and
$\frac{x}{\log x}\sqrt{\log x}\ll\cN(x)$ by \eqref{ds:eq:Nbounds}.
\end{proof}

The same statements hold, with constants depending on the field, for the ring of integers
of any imaginary quadratic field of class number one, where ``split'' refers to that
field and the finitely many ramified primes contribute bounded Euler factors.

\subsection{Remarks on the statement}

\begin{remark}\label{ds:rem:Enecessary}
(1) Equivalently: for $\theta$ off the major arcs, all but $\sqrt\eps\,\cN(X)$ norms
$n\le X$ have $|S_n(\theta)|\le\sqrt\eps\,r(n)$.

(2) Both exclusions are necessary. At $\theta=a/q$ the ratio $S_n(a/q)/r(n)$ is, for
typical $n$, close to a normalised complete exponential sum over the classes of norm $n$
modulo $q$, which does not tend to zero for fixed $q$. For $|\theta|\le K/\sqrt X$,
$S_n(\theta)/r(n)$ is close to the Bessel function $J_0(2\pi|\theta|\sqrt n)$ for typical
$n$, by angular equidistribution. The exceptional set of $n$ is also necessary: for
$\theta=1/(1-2i)$ and every $n\in\cN$ divisible by $5$ exactly once the ratio
$S_n(\theta)/r(n)$ equals $\frac38$ (half of the points of $\Phi_n$ are divisible by $1+2i$
and have phase $1$, and the phases of the other half average to $-\frac14$), and such $n$
have positive density among the norms. The right notion of height is the norm of the Gaussian denominator: the point
$\frac15+\frac25i=1/(1-2i)$ has height $5$, and $\frac12+\frac12i=1/(1-i)$ has height $2$
with $|S_n|=r(n)$ for every $n$.

(3) A second moment over $n$ does not give the theorem with bounded $Q$. In
$\sum_{n\le X}|S_n(\theta)|^2$ the integers with very many representations dominate, and
with the weight $r(n)^{-2}$ one is led to exponential sums with a multiplicative weight of
mean $(\log X)^{-3/4}$, for which the available bounds need denominators larger than a
power of $\log X$. The proof below avoids this by taking out of $n$ only a bounded part.

(4) The range $K/\sqrt X<|\theta|$, $|\theta|$ small, is not covered by angular
equidistribution of $\Phi_n$ against a bounded number of Hecke characters, since the
angular frequencies involved are of size $|\theta|\sqrt n$, which is unbounded.
\end{remark}

\subsection{The window factorisation}

Fix $5\le P_1<P_2$, let $\cW$ be the set of split primes in $[P_1,P_2]$ and
$\kappa=\sum_{p\in\cW}1/p$. For $n\in\cN$ write
\[
n=n_1n_2,\qquad n_1=n_1(n)=\prod_{p\in\cW}p^{v_p(n)} .
\]
Both factors are norms and they are coprime.

\begin{lemma}\label{ds:lem:window}
For $n\in\cN$ and $\theta\in\C$,
\begin{equation}\label{ds:eq:window}
S_n(\theta)=\frac14\sum_{y\in\Phi_{n_2}}S_{n_1}(\theta\conj y),\qquad r(n)=\frac{r(n_1)r(n_2)}4,\qquad
\frac{|S_n(\theta)|}{r(n)}\le\frac1{r(n_2)}\sum_{y\in\Phi_{n_2}}\bigl|G_{n_1}(\theta\conj y)\bigr| ,
\end{equation}
where $G_m=S_m/r(m)$. Moreover, for every $m\in\cN$,
\begin{equation}\label{ds:eq:Gsquare}
|G_m(\phi)|^2=\frac1{r(m)^2}\sum_{x,x'\in\Phi_m}e\bigl(\ip{\phi}{x-x'}\bigr),
\end{equation}
a trigonometric polynomial with nonnegative coefficients of sum $1$, in which the
frequency $0$ has coefficient $1/r(m)$ and all frequencies $b=x-x'$ satisfy
$|b|\le2\sqrt m$.
\end{lemma}

\begin{proof}
By unique factorisation and $\gcd(n_1,n_2)=1$, every $z\in\Phi_n$ can be written as
$z=xy$ with $x\in\Phi_{n_1}$, $y\in\Phi_{n_2}$ in exactly four ways (the pairs
$(\epsilon x,\epsilon^{-1}y)$, $\epsilon\in\cO^\times$), and $\ip\theta{xy}=\ip{\theta\conj y}{x}$.
This gives the first two statements; the third follows by the triangle inequality.
\eqref{ds:eq:Gsquare} is the expansion of the square of a real sum.
\end{proof}

Let $\cG$ be the set of squarefree integers $m$ all of whose prime factors lie in $\cW$
and with $\kappa/4\le\omega(m)\le4\kappa$. For $m\in\cG$,
\begin{equation}\label{ds:eq:r0N0}
r(m)=4\cdot2^{\omega(m)}\ge r_0:=4\cdot2^{\kappa/4},\qquad m\le N_0:=P_2^{4\kappa}.
\end{equation}
For $y\in\cO\setminus\{0\}$ put $w_{\cW}(y)=1/r(N(y))$ if $N(y)$ has no prime factor in
$\cW$, and $w_{\cW}(y)=0$ otherwise. The map $n\mapsto(n_1,n_2)$ is a bijection from the
norms $n\le X$ with $n_1(n)\in\cG$ onto the pairs $(m,n_2)$ with $m\in\cG$, $n_2\in\cN$
free of prime factors in $\cW$, and $mn_2\le X$. Summing \eqref{ds:eq:window} and using
$\sum_{y\in\Phi_{n_2}}1/r(n_2)=1$ and the Cauchy--Schwarz inequality, we get
\begin{equation}\label{ds:eq:CS}
\begin{aligned}
\sum_{\substack{n\le X,\ n\in\cN\\ n_1(n)\in\cG}}\frac{|S_n(\theta)|}{r(n)}
&\le\sum_{m\in\cG}\sum_{0<N(y)\le X/m}w_{\cW}(y)\,|G_m(\theta\conj y)|\\
&\le\cN(X)^{1/2}\Bigl(\sum_{m\in\cG}\sum_{0<N(y)\le X/m}w_{\cW}(y)\,|G_m(\theta\conj y)|^2\Bigr)^{1/2},
\end{aligned}
\end{equation}
because $\sum_{m\in\cG}\sum_{0<N(y)\le X/m}w_{\cW}(y)=\#\{n\le X:\ n\in\cN,\ n_1(n)\in\cG\}\le\cN(X)$.

\subsection{The sieve majorant}

Let $z>P_2$. For a set $\cQ$ of split primes less than $z$ and $y\in\cO\setminus\{0\}$
let $\rho_{\cQ}(y)=1$ if $N(y)$ has no prime factor in $\cQ$, and $\rho_{\cQ}(y)=0$
otherwise, and let
\[
V_{\cQ}=\prod_{p\in\cQ}\Bigl(1-\frac1p\Bigr)^2 ,
\]
the density of the set of $y\in\cO$ divisible by neither $\varpi_p$ nor $\conj\varpi_p$
for all $p\in\cQ$. Let $\bQ$ be the random set that contains every prime of $\cW$ and
contains each other split prime less than $z$ independently with probability $\frac12$.
By \eqref{ds:eq:rn}, for every $y\ne0$,
\begin{equation}\label{ds:eq:majorant}
w_{\cW}(y)\ \le\ \tfrac14\,1\bigl[\text{no prime of }\cW\text{ divides }N(y)\bigr]\cdot
2^{-\#\{p<z\ \mathrm{split},\ p\notin\cW,\ p\mid N(y)\}}=\tfrac14\,\E\,\rho_{\bQ}(y),
\end{equation}
since the probability that none of $k$ given primes outside $\cW$ lies in $\bQ$ is
$2^{-k}$. This is a pointwise inequality without constants. By independence,
\[
\E\,V_{\bQ}=\prod_{p\in\cW}\Bigl(1-\frac1p\Bigr)^2\prod_{\substack{p<z\ \mathrm{split}\\ p\notin\cW}}\Bigl(1-\frac1p+\frac1{2p^2}\Bigr).
\]
Since $\sum_{m\in\cG}1/m\le\prod_{p\in\cW}(1+1/p)$ and $(1-1/p)^2(1+1/p)\le1-1/p$, Mertens'
theorem gives an absolute constant $C_0$ with
\begin{equation}\label{ds:eq:EV}
\Bigl(\sum_{m\in\cG}\frac1m\Bigr)\,\E\,V_{\bQ}\ \le\prod_{p<z\ \mathrm{split}}\Bigl(1-\frac1p+\frac1{2p^2}\Bigr)\ \le\ \frac{C_0}{\sqrt{\log z}} .
\end{equation}

\subsection{Exponential sums over sifted Gaussian integers}

\begin{lemma}[Lemma R]\label{ds:lem:R}
There is an absolute constant $C_3$ with the following property. Let
$0<\gamma\le\frac1{20}$ and $Q_1,K_1\ge1$. There is $Y_0=Y_0(\gamma)$ such that for all
$Y\ge Y_0$, all $2\le z\le Y^{2\gamma}$, all sets $\cQ$ of split primes less than $z$ and
all $\phi\in\C$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\displaystyle\sum_{0<N(y)\le Y}\rho_{\cQ}(y)\le\pi\bigl(1+C_3e^{-1/(20\gamma)}\bigr)V_{\cQ}Y$;
\item if $\phi\notin\fM(Q_1,K_1;Y)$ then
$\displaystyle\Bigl|\sum_{0<N(y)\le Y}\rho_{\cQ}(y)\,e(\ip\phi y)\Bigr|\le
C_3\bigl(e^{-1/(20\gamma)}+Q_1^{-1/2}+K_1^{-3/2}\bigr)V_{\cQ}Y$.
\end{enumerate}
\end{lemma}

The proof is in Section~\ref{ds:sec:proofR}. The point of the lemma is its uniformity in
$\cQ$ and that the sifting range is $Y^{2\gamma}$ with $\gamma$ small; this is why sums of
type I suffice.

\subsection{The exceptional norms}

\begin{lemma}\label{ds:lem:X}
There is an absolute constant $C_2$ such that for every window and all $X\ge P_2^4$,
\[
\#\{n\le X:\ n\in\cN,\ n_1(n)\notin\cG\}\ \le\ C_2\bigl(e^{-\kappa/4}+P_1^{-1}\bigr)\,\cN(X).
\]
\end{lemma}

\begin{proof}
If $n_1(n)\notin\cG$ then $\omega_{\cW}(n)<\kappa/4$, or $\omega_{\cW}(n)>4\kappa$, or
$p^2\mid n$ for some $p\in\cW$. By Lemma~\ref{ds:lem:HR} with $y=\frac12$ and $y=2$, and
$1+t\le e^t$,
\begin{align*}
\#\{n\le X:\ n\in\cN,\ \omega_{\cW}(n)\le\kappa/4\}&\le2^{\kappa/4}\sum_{n\le X,\,n\in\cN}2^{-\omega_{\cW}(n)}\le C_1\,2^{\kappa/4}e^{-\kappa/2}\,\cN(X),\\
\#\{n\le X:\ n\in\cN,\ \omega_{\cW}(n)\ge4\kappa\}&\le2^{-4\kappa}\sum_{n\le X,\,n\in\cN}2^{\omega_{\cW}(n)}\le C_1\,2^{-4\kappa}e^{\kappa}\,\cN(X),
\end{align*}
and $2^{1/4}e^{-1/2}<e^{-1/4}$, $2^{-4}e<e^{-1/4}$. If $p^2\mid n$ with $p\in\cW$ then
$n/p^2\in\cN$, and $X/p^2\ge\sqrt X$ because $p\le P_2\le X^{1/4}$; by \eqref{ds:eq:Nbounds}
the number of such $n$ is at most
$\sum_{p\ge P_1}\cN(X/p^2)\ll\sum_{p\ge P_1}X/(p^2\sqrt{\log X})\ll\cN(X)/P_1$.
(The last step uses the lower bound of \eqref{ds:eq:Nbounds}, which holds for $X\ge X_1$; for
$P_2^4\le X<X_1$ the count is at most $X_1$ and $\cN(X)/P_1\ge P_2^{-1}\ge X_1^{-1/4}$, so
the bound holds after enlarging $C_2$ by an absolute constant.)
\end{proof}

\subsection{Proof of Theorem~\ref{thm:introE}, given Lemma~\ref{ds:lem:R}}

Let $0<\eps\le1$. We choose the parameters in the following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\gamma\in(0,\frac1{20}]$ with $C_3e^{-1/(20\gamma)}\le1/10$ and
$C_0C_3e^{-1/(20\gamma)}/\sqrt\gamma\le\eps^2/32$. This is possible because
$e^{-1/(20\gamma)}/\sqrt\gamma\to0$ as $\gamma\to0$.
\item $Q_1,K_1\ge1$ with $C_0C_3(Q_1^{-1/2}+K_1^{-3/2})/\sqrt\gamma\le\eps^2/32$. Write
$\eps_R=C_3(e^{-1/(20\gamma)}+Q_1^{-1/2}+K_1^{-3/2})$; then $C_0\eps_R/\sqrt\gamma\le\eps^2/16$.
\item $P_1\ge5$ with $C_2/P_1\le\eps/4$, and then $P_2$ so large that $\kappa$ satisfies
$C_2e^{-\kappa/4}\le\eps/4$ and $4C_0/(r_0\sqrt\gamma)\le\eps^2/16$, with $r_0$ as in
\eqref{ds:eq:r0N0}. This is possible because $\sum_{p\equiv1\,(4)}1/p$ diverges.
\item $Q=4N_0Q_1$ and $K=\sqrt{N_0}\,K_1$, with $N_0$ as in \eqref{ds:eq:r0N0}.
\item $X_0=\max\bigl(N_0Y_0(\gamma),\ N_0^2,\ P_2^{2/\gamma},\ P_2^4,\ X_1\bigr)$, with $X_1$ as in
\eqref{ds:eq:Nbounds}.
\end{enumerate}
The parameters $Q_1,K_1$ of Lemma~\ref{ds:lem:R} do not depend on the window, because the
lemma is uniform in $\cQ$; so there is no circularity.

Let $X\ge X_0$, $\theta\notin\fM(Q,K;X)$ and $z=X^{\gamma}$, so that $z>P_2$. Fix
$m\in\cG$ and put $Y=X/m$. Then $Y\ge X/N_0\ge Y_0$ and $z\le Y^{2\gamma}$, because
$m^2\le N_0^2\le X$. Let $\cQ$ be a realisation of $\bQ$. By \eqref{ds:eq:Gsquare},
\[
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)\,|G_m(\theta\conj y)|^2=\frac1{r(m)^2}\sum_{x,x'\in\Phi_m}\ \sum_{0<N(y)\le Y}\rho_{\cQ}(y)\,e\bigl(\ip{\theta\conj b}{y}\bigr),\qquad b=x-x',
\]
since $\ip{\theta\conj y}{b}=\ip{\theta\conj b}{y}$. The $r(m)$ terms with $b=0$ contribute at
most $\pi(1+\frac1{10})V_{\cQ}Y/r(m)\le4V_{\cQ}Y/r_0$ by Lemma~\ref{ds:lem:R}(i). For $b\ne0$ we
claim that $\theta\conj b\notin\fM(Q_1,K_1;Y)$. Otherwise $\theta\conj b=a/q+\beta$ with
$0<N(q)\le Q_1$ and $|\beta|\le K_1/\sqrt Y$, and then
\[
\theta=\frac{a}{q\conj b}+\frac{\beta}{\conj b},\qquad N(q\conj b)\le4mQ_1\le Q,\qquad
\Bigl|\frac\beta{\conj b}\Bigr|\le\frac{K_1\sqrt m}{\sqrt X}\le\frac K{\sqrt X},
\]
because $1\le|b|\le2\sqrt m$; this contradicts $\theta\notin\fM(Q,K;X)$. So
Lemma~\ref{ds:lem:R}(ii) bounds each term with $b\ne0$ by $\eps_RV_{\cQ}Y$, and
\[
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)\,|G_m(\theta\conj y)|^2\le\Bigl(\frac4{r_0}+\eps_R\Bigr)V_{\cQ}\,\frac Xm .
\]
Taking the expectation over $\bQ$, using \eqref{ds:eq:majorant} for the nonnegative function
$y\mapsto|G_m(\theta\conj y)|^2$, summing over $m\in\cG$ and using \eqref{ds:eq:EV} with
$\log z=\gamma\log X$:
\[
\sum_{m\in\cG}\sum_{0<N(y)\le X/m}w_{\cW}(y)\,|G_m(\theta\conj y)|^2\le\frac14\Bigl(\frac4{r_0}+\eps_R\Bigr)\frac{C_0}{\sqrt\gamma}\cdot\frac{X}{\sqrt{\log X}}
\le\Bigl(\frac4{r_0}+\eps_R\Bigr)\frac{C_0}{\sqrt\gamma}\,\cN(X)\le\frac{\eps^2}{8}\,\cN(X),
\]
by \eqref{ds:eq:Nbounds} and the choices (2) and (3). By \eqref{ds:eq:CS} the norms $n\le X$ with
$n_1(n)\in\cG$ contribute at most $\frac\eps2\cN(X)$ to the sum in the theorem. The other
norms contribute at most their number, which is at most $\frac\eps2\cN(X)$ by
Lemma~\ref{ds:lem:X} and the choice (3). \qed

\begin{remark}[Effectivity]
The dependence of $Q,K,X_0$ on $\eps$ is effective. One may take
$\gamma\asymp1/\log(1/\eps)$, $\kappa\asymp\log(1/\eps)$ and $P_1\asymp1/\eps$; then
$\log P_2\le\eps^{-C}$ and $Q,K\le N_0Q_1K_1\le\exp(\eps^{-C})$. We have not tried to
optimise this.
\end{remark}

\subsection{Proof of Lemma~\ref{ds:lem:R}}\label{ds:sec:proofR}

Throughout, $\Delta=Y^{1/10}$ is the level of the sieve, $s=\log\Delta/\log z$, so that
$s\ge1/(20\gamma)$ when $z\le Y^{2\gamma}$, and $L=\lfloor Y^{1/8}\rfloor$. The condition
$\gamma\le\frac1{20}$ gives $z\le\Delta$. Constants implied by $\ll$ are absolute, and
$Y$ is assumed larger than a suitable absolute constant.

\subsubsection*{Sieve weights}

We use the fundamental lemma of sieve theory in the form of
\cite[Lemma~6.3]{iwaniec-kowalski}: \emph{for $\kappa_0>0$ and $\Delta>1$ there are real
numbers $\lambda_d^{\pm}$, depending only on $\kappa_0$ and $\Delta$, with
$\lambda_1^\pm=1$, $|\lambda_d^\pm|\le1$, $\lambda_d^\pm=0$ for $d\ge\Delta$, and
$\sum_{d\mid n}\lambda_d^-\le0\le\sum_{d\mid n}\lambda_d^+$ for all integers $n>1$ all of
whose prime factors are smaller than $\Delta$ (the only $n$ to which we apply it), such
that for every multiplicative function $g$ with $0\le g(p)<1$ and}
\[
\prod_{w\le p<z}\bigl(1-g(p)\bigr)^{-1}\le\Bigl(\frac{\log z}{\log w}\Bigr)^{\kappa_0}\Bigl(1+\frac{K_0}{\log w}\Bigr)\qquad(2\le w<z\le\Delta)
\]
\emph{one has}
$\sum_{d\mid P(z)}\lambda_d^\pm g(d)=\bigl(1+O(e^{-s}(1+K_0/\log z)^{10})\bigr)\prod_{p<z}(1-g(p))$,
\emph{where $P(z)$ is the product of the primes less than $z$, $s=\log\Delta/\log z$, and
the implied constant depends only on $\kappa_0$.}

For a set $\cQ$ of split primes less than $z$ let $g(p)=2/p-1/p^2$ for $p\in\cQ$ and
$g(p)=0$ for the other primes. Then $1-g(p)=(1-1/p)^2$ on $\cQ$, $g(p)\le\frac9{25}$,
$\prod_{p<z}(1-g(p))=V_{\cQ}$, and by Mertens' theorem the dimension condition holds with
$\kappa_0=2$ and an absolute $K_0$, for every $\cQ$. Let $P_{\cQ}=\prod_{p\in\cQ}p$. For
$y\in\cO\setminus\{0\}$ apply the inequalities to $n=\gcd(N(y),P_{\cQ})$: the functions
\[
\vartheta^\pm(y)=\sum_{d\mid\gcd(N(y),P_{\cQ})}\lambda_d^\pm\qquad\text{satisfy}\qquad\vartheta^-\le\rho_{\cQ}\le\vartheta^+ .
\]
For a squarefree $d\mid P_{\cQ}$, since $p\mid N(y)$ if and only if $\varpi_p\mid y$ or
$\conj\varpi_p\mid y$,
\[
1_{d\mid N(y)}=\prod_{p\mid d}\bigl(1_{\varpi_p\mid y}+1_{\conj\varpi_p\mid y}-1_{p\mid y}\bigr)=\sum_{\alpha\in A(d)}\epsilon_\alpha\,1_{\alpha\mid y},
\]
where $A(d)$ is the set of products $\alpha=\prod_{p\mid d}\alpha_p$ with
$\alpha_p\in\{\varpi_p,\conj\varpi_p,p\}$ and $\epsilon_\alpha=\pm1$. We have
$d\le N(\alpha)\le d^2$, $\sum_{\alpha\in A(d)}\epsilon_\alpha/N(\alpha)=g(d)$, and $\alpha$
determines $d$. Put $c_\alpha^\pm=\lambda_d^\pm\epsilon_\alpha$ for $\alpha\in A(d)$; then
$|c_\alpha^\pm|\le1$, $c^\pm_\alpha=0$ unless $N(\alpha)<\Delta^2$, and
\begin{equation}\label{ds:eq:Vpm}
\vartheta^\pm(y)=\sum_{\alpha\mid y}c_\alpha^\pm,\qquad
V^\pm:=\sum_\alpha\frac{c_\alpha^\pm}{N(\alpha)}=\sum_{d\mid P_{\cQ}}\lambda_d^\pm g(d)=\bigl(1+O(e^{-s})\bigr)V_{\cQ} .
\end{equation}
The number of $y\in\alpha\cO$ with $0<N(y)\le Y$ is $\pi Y/N(\alpha)+O(\sqrt Y/|\alpha|)$
for $N(\alpha)\le Y$, and $\sum_{N(\alpha)<\Delta^2}1/|\alpha|\ll\Delta$, the sum being
over Gaussian integers. Hence
\begin{equation}\label{ds:eq:thetasum}
\sum_{0<N(y)\le Y}\vartheta^\pm(y)=\pi YV^\pm+O(\Delta\sqrt Y),\qquad
\sum_{0<N(y)\le Y}(\vartheta^+-\vartheta^-)(y)\ll e^{-s}V_{\cQ}Y+\Delta\sqrt Y .
\end{equation}
By Mertens' theorem for the primes $p\equiv1\ (\mathrm{mod}\ 4)$, $V_{\cQ}\ge\prod_{p<z,\ p\equiv1\,(4)}(1-1/p)^2\gg1/\log z\ge1/\log Y$.
So $\Delta\sqrt Y=Y^{3/5}\le V_{\cQ}Y/\log Y$ for large $Y$, and in general every quantity
that is $O(Y^{0.99})$ is $O(V_{\cQ}Y/\log Y)$. With this, \eqref{ds:eq:thetasum} gives
\[
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)\le\pi V_{\cQ}Y\bigl(1+O(e^{-s}+1/\log Y)\bigr),
\]
which is (i) once $Y_0(\gamma)$ is so large that $1/\log Y_0\le e^{-1/(20\gamma)}$. It
also gives
\begin{equation}\label{ds:eq:rhoT}
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)e(\ip\phi y)=\sum_{N(\alpha)<\Delta^2}c_\alpha^+\,T_\alpha(\phi)+O\Bigl(\bigl(e^{-s}+\frac1{\log Y}\bigr)V_{\cQ}Y\Bigr),
\end{equation}
where
$T_\alpha(\phi)=\sum_{0<N(y')\le Y/N(\alpha)}e\bigl(\ip{\conj\alpha\phi}{y'}\bigr)$, and
where we wrote $y=\alpha y'$ and used $\ip{\phi}{\alpha y'}=\ip{\conj\alpha\phi}{y'}$.

\subsubsection*{Rational approximation}

Consider the $(L+1)^2$ points $q\phi$ modulo $\cO$ with $q=u+iv$, $0\le u,v\le L$, in the
torus $\C/\cO$ divided into $L^2$ squares of side $1/L$. Two of them lie in one square,
and their difference gives $q_0\in\cO$ with $0<|q_0|\le\sqrt2L$ and
$|q_0\phi-a_0|\le\sqrt2/L$ for some $a_0\in\cO$. Dividing $a_0$ and $q_0$ by their greatest
common divisor we obtain
\begin{equation}\label{ds:eq:dirichlet}
\phi=\frac aq+\beta,\qquad a,q\in\cO\ \text{coprime},\qquad0<|q|\le\sqrt2L,\qquad|\beta|\le\frac{\sqrt2}{L|q|} .
\end{equation}
In particular $N(q)\le2Y^{1/4}$ and $|\beta|\le2Y^{-1/8}$.

\subsubsection*{Large denominators: sums of type I}

For $\psi\in\C$ let $\|\psi\|=\dist(\psi,\cO)$. Let $\varrho\ge1$ and consider
$T=\sum_{y\in\cO,\ 0<|y|\le\varrho}e(\ip\psi y)$. Writing $\psi=\psi_1+i\psi_2$ and
$y=y_1+iy_2$, we have $\ip\psi y=\psi_1y_1+\psi_2y_2$. The points of the disc with a fixed
$y_2$ form an interval in $y_1$, and there are at most $2\varrho+1\le3\varrho$ values of
$y_2$; summing the geometric progressions along these rows, or along the columns, and
using that the distance of $\psi_1$ or of $\psi_2$ to $\Z$ is at least $\|\psi\|/\sqrt2$,
we get (adding $1$ for the point $y=0$)
\begin{equation}\label{ds:eq:rows}
|T|\le1+3\varrho\min\Bigl(3\varrho,\frac1{\sqrt2\,\|\psi\|}\Bigr)\le4\varrho\min\Bigl(3\varrho,\frac1{\|\psi\|}\Bigr).
\end{equation}
We apply this to $T_\alpha(\phi)$ with $\psi=\conj\alpha\phi$ and
$\varrho=\sqrt Y/|\alpha|\ge1$.

\emph{Spacing.} Let $\alpha\ne\alpha'$ be Gaussian integers with $|\alpha-\alpha'|\le|q|/4$.
Then $q$ does not divide $(\conj\alpha-\conj\alpha')a$, because $a$ is prime to $q$ and
$0<|\alpha-\alpha'|<|q|$. So $(\conj\alpha-\conj\alpha')a/q$ lies in $q^{-1}\cO\setminus\cO$,
which is at distance at least $1/|q|$ from $\cO$, and by \eqref{ds:eq:dirichlet}
$|(\alpha-\alpha')\beta|\le\frac{|q|}4\cdot\frac{\sqrt2}{L|q|}\le\frac1{2|q|}$ since
$|q|\le\sqrt2L$. Hence $\|(\conj\alpha-\conj\alpha')\phi\|\ge1/(2|q|)$. Therefore, for
$\alpha$ in a disc $B$ of diameter at most $|q|/4$, the points $\conj\alpha\phi$ modulo
$\cO$ are $1/(2|q|)$-separated. At most one of them has $\|\conj\alpha\phi\|<1/(4|q|)$, and
by a packing argument at most $Cj$ of them have $\|\conj\alpha\phi\|$ in
$[j,j+1)/(4|q|)$, for each $1\le j\le4|q|$. Consequently
\[
\sum_{\alpha\in B}\min\Bigl(3\varrho,\frac1{\|\conj\alpha\phi\|}\Bigr)\le3\varrho+\sum_{j\le4|q|}Cj\cdot\frac{4|q|}{j}\le3\varrho+C|q|^2
\]
for any $\varrho\ge1$. If $B\subset\{0<|\alpha|\le|q|/4\}$, the term $3\varrho$ can be
omitted: comparing $\alpha$ with $\alpha'=0$ shows $\|\conj\alpha\phi\|\ge1/(2|q|)$.

\emph{Dyadic summation.} Let $A\ge\frac12$ and consider the $\alpha$ with
$A<|\alpha|\le2A$; for them $\varrho\le\sqrt Y/A$. If $2A\le|q|/4$, cover the annulus by
$O(1)$ discs of diameter $|q|/4$ inside $\{|\alpha|\le|q|/4\}$; by \eqref{ds:eq:rows},
$\sum_{A<|\alpha|\le2A}|T_\alpha|\ll(\sqrt Y/A)\,|q|^2$. If $2A>|q|/4$, cover it by
$O(A^2/|q|^2)$ discs of diameter $|q|/4$:
$\sum_{A<|\alpha|\le2A}|T_\alpha|\ll(\sqrt Y/A)(A^2/|q|^2)(\sqrt Y/A+|q|^2)=Y/N(q)+\sqrt YA$.
Summing over $A=2^{i-1}$, $i\ge0$, $A<\Delta$:
\begin{equation}\label{ds:eq:typeI}
\sum_{N(\alpha)<\Delta^2}|T_\alpha(\phi)|\ \ll\ \frac{Y\log\Delta}{N(q)}+\sqrt Y\,\Delta+\sqrt Y\,N(q)\ \ll\ \frac{Y\log Y}{N(q)}+Y^{3/4}.
\end{equation}
\emph{If $N(q)>(\log Y)^3$}, then \eqref{ds:eq:rhoT} and \eqref{ds:eq:typeI} give
\begin{equation}\label{ds:eq:caseI}
\Bigl|\sum_{0<N(y)\le Y}\rho_{\cQ}(y)e(\ip\phi y)\Bigr|\ll\frac{Y}{(\log Y)^2}+\Bigl(e^{-s}+\frac1{\log Y}\Bigr)V_{\cQ}Y\ll\Bigl(e^{-s}+\frac1{\log Y}\Bigr)V_{\cQ}Y .
\end{equation}
The logarithm in \eqref{ds:eq:typeI} is the reason why this case requires
$N(q)>(\log Y)^3$ and not merely $N(q)>Q_1$.

\subsubsection*{Small denominators: the fundamental lemma in residue classes}

Let $N(q)\le(\log Y)^3$ and put $\ell=N(q)=q\conj q\in\Z$. Then $q\mid\ell$, and
$y\mapsto e(\ip{a/q}{y})$ has period $\ell$, because
$\ip{a/q}{\ell t}=\re(a\conj q\,\conj t)\in\Z$ for $t\in\cO$. Let
$\cQ'=\{p\in\cQ:p\nmid\ell\}$ and let $\cR\subset\cO/\ell$ be the set of classes $\xi$
that are divisible by neither $\varpi_p$ nor $\conj\varpi_p$, for every $p\in\cQ$ with
$p\mid\ell$. Then for $y\ne0$
\[
\rho_{\cQ}(y)=1_{\cR}(y\bmod\ell)\,\rho_{\cQ'}(y),\qquad V_{\cQ}=V_{\cQ'}\,\frac{|\cR|}{\ell^2},
\]
the second by the Chinese remainder theorem. Thus the primes of $\cQ$ that divide the
denominator are not sieved; they are treated exactly. With \eqref{ds:eq:dirichlet},
\begin{equation}\label{ds:eq:classes}
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)e(\ip\phi y)=\sum_{\xi\in\cR}e(\ip{a/q}{\xi})\sum_{\substack{0<N(y)\le Y\\ y\equiv\xi\ (\ell)}}\rho_{\cQ'}(y)\,e(\ip\beta y).
\end{equation}
We apply the construction \eqref{ds:eq:Vpm} to $\cQ'$, with weights $c_\alpha^\pm$, functions
$\vartheta^\pm$ and sums $V'^\pm=(1+O(e^{-s}))V_{\cQ'}$. Every $\alpha$ that occurs is prime to
$\ell$, so $\{y\equiv\xi\ (\ell),\ \alpha\mid y\}$ is a coset of the lattice
$\alpha\ell\cO$, a square lattice whose fundamental square has area $v=N(\alpha)\ell^2$
and diameter $h=\sqrt2|\alpha|\ell\le\sqrt Y$. For such a coset $\Lambda$, comparing each
term with the mean of $e(\ip\beta u)$ over the square centred at the point,
\[
\Bigl|\sum_{y\in\Lambda,\ N(y)\le Y}e(\ip\beta y)-\frac{J(\beta,Y)}{v}\Bigr|\le\frac{C}{v}\bigl(\sqrt Yh+Yh|\beta|\bigr),\qquad
J(\beta,Y)=\int_{|u|^2\le Y}e(\ip\beta u)\,du .
\]
Here $J(\beta,Y)=Y\,J_1(2\pi t)/t$ with $t=|\beta|\sqrt Y$ and the Bessel function $J_1$,
so that $|J(\beta,Y)|\le\pi Y$, and $|J(\beta,Y)|\le Yt^{-3/2}$ by the bound
$|J_1(x)|\le x^{-1/2}$ for $x>0$. Multiplying by $c_\alpha^+$ and summing over $\alpha$
(the excluded point $y=0$ costs $O(\Delta^2)$):
\begin{equation}\label{ds:eq:classmain}
\sum_{\substack{0<N(y)\le Y\\ y\equiv\xi\ (\ell)}}\vartheta^+(y)\,e(\ip\beta y)=\frac{J(\beta,Y)}{\ell^2}\,V'^{+}+O\Bigl(\frac{\Delta(\sqrt Y+Y|\beta|)}{\ell}+\Delta^2\Bigr),
\end{equation}
and the main term is the same number for every class $\xi$. The same computation with
$\beta=0$ for $\vartheta^+$ and $\vartheta^-$ gives
\begin{align*}
\sum_{\xi\in\cR}\ \sum_{\substack{0<N(y)\le Y\\ y\equiv\xi\ (\ell)}}(\vartheta^+-\vartheta^-)(y)
&\ll\frac{|\cR|}{\ell^2}\,e^{-s}V_{\cQ'}Y+|\cR|\Bigl(\frac{\Delta\sqrt Y}{\ell}+\Delta^2\Bigr)\\
&\le e^{-s}V_{\cQ}Y+\ell\Delta\sqrt Y+\ell^2\Delta^2 .
\end{align*}
Inserting \eqref{ds:eq:classmain} into \eqref{ds:eq:classes}, with $|\cR|\le\ell^2$,
$\ell\le(\log Y)^3$, $|\beta|\le2Y^{-1/8}$ and $\Delta=Y^{1/10}$, all error terms other
than those with $e^{-s}$ are $O(Y^{0.98})$, and we obtain
\begin{equation}\label{ds:eq:smallq}
\sum_{0<N(y)\le Y}\rho_{\cQ}(y)e(\ip\phi y)=V_{\cQ}\,J(\beta,Y)\,\frac{c_{\cR}(a/q)}{|\cR|}+O\Bigl(\bigl(e^{-s}+\frac1{\log Y}\bigr)V_{\cQ}Y\Bigr),
\end{equation}
where $c_{\cR}(a/q):=\sum_{\xi\in\cR}e(\ip{a/q}{\xi})$.

\emph{The complete sum.} Let $\fP$ be the product of the primes $\varpi_p,\conj\varpi_p$
with $p\in\cQ$, $p\mid\ell$. By inclusion and exclusion over the divisors $\delta$ of
$\fP$ (up to units), $1_{\cR}(\xi)=\sum_{\delta\mid\fP}\mu(\delta)1_{\delta\mid\xi}$,
and $\sum_{\xi\in\delta\cO/\ell\cO}e(\ip{a/q}{\xi})$ equals $\ell^2/N(\delta)$ if the
character $\xi\mapsto e(\ip{a/q}{\xi})$ is trivial on $\delta\cO$, and $0$
otherwise. Since $\cO$ is its own dual, the character is trivial on $\delta\cO$ if and
only if $a\conj\delta/q\in\cO$, that is, if and only if $\conj q\mid\delta$, because $a$ is
prime to $q$. Hence $c_{\cR}(a/q)=0$ unless $q$ is, up to a unit, a squarefree product of
primes above $\cQ$, and in that case
\[
\frac{c_{\cR}(a/q)}{|\cR|}=\frac{\mu(q)}{N(q)}\prod_{\pi\mid q}\Bigl(1-\frac1{N\pi}\Bigr)^{-1}=\mu(q)\prod_{\pi\mid q}\frac1{N\pi-1},\qquad
\Bigl|\frac{c_{\cR}(a/q)}{|\cR|}\Bigr|\le N(q)^{-1/2},
\]
because $N\pi\ge5$ for the primes $\pi$ above split primes. For $q$ a unit the ratio is $1$.

\subsubsection*{Conclusion}

Let $\phi\notin\fM(Q_1,K_1;Y)$ and let $a,q,\beta$ be as in \eqref{ds:eq:dirichlet}. If
$N(q)>(\log Y)^3$ we use \eqref{ds:eq:caseI}. If $Q_1<N(q)\le(\log Y)^3$ we use
\eqref{ds:eq:smallq} with $|J|\le\pi Y$ and $|c_{\cR}/|\cR||\le Q_1^{-1/2}$. If $N(q)\le Q_1$
then $|\beta|>K_1/\sqrt Y$, because $\phi\notin\fM(Q_1,K_1;Y)$, and we use \eqref{ds:eq:smallq}
with $|J|\le YK_1^{-3/2}$ and $|c_{\cR}/|\cR||\le1$. Since \eqref{ds:eq:smallq} holds for all
$|\beta|\le2Y^{-1/8}$, the three cases cover everything. In each case the sum is at most
$\bigl(\pi Q_1^{-1/2}+K_1^{-3/2}+C(e^{-s}+1/\log Y)\bigr)V_{\cQ}Y$. With $s\ge1/(20\gamma)$ and
$1/\log Y_0\le e^{-1/(20\gamma)}$ this is (ii). \qed

\begin{remark}
The sifted sums can be computed directly. For $\cQ$ the set of all split primes below
$40$ and $Y=10^6$, and for split primes below $100$ and $Y=4\cdot10^6$, the ratio of the
exponential sum to the number of sifted points reproduces the main term of
\eqref{ds:eq:smallq} to three or four digits (Table~\ref{tab:R}).
\end{remark}

\section{The Eisenstein integers}\label{sec:eis}

Let now $\cO=\Z[\omega]$, $\omega=e^{2\pi i/3}$, with $N(x+y\omega)=x^2-xy+y^2$, and let
$\cN$, $\Phi_n$, $r(n)$ and $S_n$ be defined as for $\Z[i]$. The unit group has order $6$,
the prime $3=-\lambda^2$ with $\lambda=\sqrt{-3}$ is ramified, the primes
$p\equiv2\pmod3$ (including $2$) are inert and the primes $p\equiv1\pmod3$ are split. An
integer is a norm if and only if every inert prime divides it to an even power, and
$r(n)=6\prod_{p\ \mathrm{split}}(v_p(n)+1)\ge6\cdot2^{\omega_s(n)}$. By a theorem of
Bernays \cite{bernays}, $\cN(X)\sim b_{\Z[\omega]}X/\sqrt{\log X}$ with
$b_{\Z[\omega]}=0.63891\ldots$ \cite{moree-osburn}.

\begin{theorem}\label{thm:eis}
Theorem~\ref{thm:introE} holds for $\cO=\Z[\omega]$, with the major arcs defined below.
\end{theorem}

\paragraph{The dual lattice and the torus.} We keep $\ip\theta z=\re(\theta\conj z)$. The
dual lattice of $\cO$ is
\[
\cO^\star=\{\theta:\ \ip\theta z\in\Z\ \text{for all }z\in\cO\}=\frac{2}{\sqrt{-3}}\,\cO ,
\]
a triangular lattice with minimal length $2/\sqrt3$ and cell area $2/\sqrt3$; it is an
$\cO$-module. The functions $S_n$ live on $\T^\star=\C/\cO^\star$. The major
arcs are
\[
\fM(Q,K;X)=\Bigl\{\theta:\ \Bigl|\theta-\frac aq\Bigr|\le\frac K{\sqrt X}\ \text{for some }a\in\cO^\star,\ q\in\cO,\ 0<N(q)\le Q\Bigr\},
\]
a set invariant under $\cO^\star$. Lemma~\ref{ds:lem:HR} holds with the Euler factor $(1-\frac13)^{-1}$ at $p=3$, and
\eqref{ds:eq:Nbounds} holds since $b_{\Z[\omega]}/2>\frac14$.

\paragraph{The proof.} The changes in the proof of Section~\ref{sec:gauss} are the
following.
\begin{itemize}[leftmargin=2em]
\item Window: split primes $p\equiv1\pmod3$, $P_1\ge7$. In Lemma~\ref{ds:lem:window},
$z=xy$ in exactly six ways, so $S_n(\theta)=\frac16\sum_{y\in\Phi_{n_2}}S_{n_1}(\theta\conj y)$
and $r(n)=r(n_1)r(n_2)/6$; the point $\theta\conj y$ is well defined modulo $\cO^\star$
because $\cO^\star\conj y\subset\cO^\star$. In \eqref{ds:eq:r0N0}, $r(m)=6\cdot2^{\omega(m)}$ and
$r_0=6\cdot2^{\kappa/4}$.
\item Majorant: \eqref{ds:eq:majorant} holds with $\frac16$ in place of $\frac14$;
\eqref{ds:eq:EV} uses Mertens' theorem for the progression $1$ modulo $3$.
\item Lemma~\ref{ds:lem:R}: in (i) the constant $\pi$ becomes $2\pi/\sqrt3$, the density of
$\cO$ times $\pi$; (ii) is unchanged. In the assembly, the diagonal terms contribute at
most $\frac{2\pi}{\sqrt3}(1+\frac1{10})V_{\cQ}Y/r(m)\le4V_{\cQ}Y/r_0$, and $|b|\ge1$ for
$0\ne b\in\cO$, so $Q=4N_0Q_1$ and $K=\sqrt{N_0}K_1$ as before. Lemma~\ref{ds:lem:X} is
unchanged.
\item Sieve weights: the same $g(p)=2/p-1/p^2$ on split primes ($g(p)\le\frac{13}{49}$);
the number of $y\in\alpha\cO$ with $0<N(y)\le Y$ is
$\frac{2\pi}{\sqrt3}Y/N(\alpha)+O(\sqrt Y/|\alpha|)$.
\item Rational approximation: take $q=u+v\omega$ with $0\le u,v\le L$, and divide a
fundamental parallelogram of $\cO^\star$ into $L^2$ similar cells, of diameter $2/L$. This
gives $\phi=a/q+\beta$ with $a\in\cO^\star$, $q\in\cO$, $0<|q|\le\sqrt3L$,
$|\beta|\le2/(L|q|)$, and $\frac{\sqrt{-3}}2a$ prime to $q$. Thus $N(q)\le3Y^{1/4}$ and
$|\beta|\le3Y^{-1/8}$ for large $Y$, in place of $2Y^{1/4}$ and $2Y^{-1/8}$; these bounds
are used only in \eqref{ds:eq:typeI} and in the estimate $O(Y^{0.98})$ of the error terms,
which are unaffected.
\item Type I: sum along the lines of $\cO$ in the directions $1$ and $\omega$; there are
at most $4\varrho$ lines, and $\|\psi\|:=\dist(\psi,\cO^\star)\le2\max$ of the distances of
$\ip\psi1$ and $\ip\psi\omega$ to $\Z$. This gives \eqref{ds:eq:rows} with other absolute
constants. Spacing: $(\conj\alpha-\conj\alpha')a/q\in q^{-1}\cO^\star\setminus\cO^\star$ is at
distance at least $2/(\sqrt3|q|)\ge1/|q|$ from $\cO^\star$ (write $a=\frac2{\sqrt{-3}}a'$
with $a'\in\cO$ prime to $q$, and use $\cO^\star=\frac2{\sqrt{-3}}\cO$), and
$|(\alpha-\alpha')\beta|\le\frac{|q|}8\cdot\frac2{L|q|}\le1/(2|q|)$ when
$|\alpha-\alpha'|\le|q|/8$, since $|q|\le\sqrt3L\le2L$; so one uses discs of
diameter $|q|/8$. The bound \eqref{ds:eq:typeI} is unchanged.
\item Small denominators: $\ell=N(q)$ is a period of $y\mapsto e(\ip{a/q}y)$ because
$a\conj q\in\cO^\star$. The cosets of $\alpha\ell\cO$ have cell area
$\frac{\sqrt3}2N(\alpha)\ell^2$, and $J(\beta,Y)$ is unchanged, so $V_{\cQ}J(\beta,Y)$ in
\eqref{ds:eq:smallq} is multiplied by $2/\sqrt3$. The character $\xi\mapsto e(\ip{a/q}\xi)$
is trivial on $\delta\cO$ if and only if $a\conj\delta/q\in\cO^\star$, that is, if and only if
$\conj q\mid\delta$. The formula for $c_{\cR}(a/q)/|\cR|$ is the same, and $N\pi\ge7$.
\end{itemize}

\section{Number fields: notation and cited theorems}\label{nc:sec:not}

\subsection{The setting}\label{nc:sub:setting}

Throughout, $K\subset\C$ is a number field with $\overline K=K$ and $K\not\subset\R$;
$\tau$ is the restriction of complex conjugation to $K$, $F=K\cap\R$ is its fixed field,
so $[K:F]=2$, and $N=N_{K/F}$, $N(z)=z\,\tau z$. Let $g=[F:\Q]$. A place $\rho$ of $F$ is
of one of three kinds:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \emph{Euclidean}: $\rho$ is real and $K\otimes_FF_\rho\cong\C$. Above $\rho$ there is
one complex place $\sigma_\rho$ of $K$, and $\rho(N(z))=|\sigma_\rho z|^2$.
\item \emph{Lorentzian}: $\rho$ is real and $K\otimes_FF_\rho\cong\R\times\R$. Above
$\rho$ there are two real places $\sigma_\rho$ and $\sigma'_\rho=\sigma_\rho\circ\tau$ of
$K$, and $\rho(N(z))=\sigma_\rho(z)\,\sigma'_\rho(z)$.
\item \emph{complex}: then $K\otimes_FF_\rho\cong\C\times\C$, there are two complex
places $\sigma_\rho$, $\sigma'_\rho=\sigma_\rho\circ\tau$ of $K$ above $\rho$, and
$\rho(N(z))=\sigma_\rho(z)\,\sigma'_\rho(z)$ for an embedding $\rho$ and the embedding
$\sigma_\rho$ of $K$ that extends it.
\end{itemize}
Let $e$, $l$, $s$ be the numbers of Euclidean, Lorentzian and complex places, so
$g=e+l+2s$, and let $k=l+s$. The place $\rho_1$ given by the inclusion $F\subset\R$ is
Euclidean, with $\sigma_{\rho_1}$ the inclusion $K\subset\C$; so $e\ge1$. The field $K$ is
CM if and only if $k=0$. We write $n_\rho\in\{1,2\}$ and $n_\sigma\in\{1,2\}$ for the
local degrees of places of $F$ and of $K$ ($1$ for real, $2$ for complex places).

\emph{Radii} are vectors $R=(R_\sigma)_\sigma\in\R_{>0}^{e+2k}$ indexed by the places
$\sigma$ of $K$. For a fractional ideal $\fa$ of $K$ the \emph{model set} (or \emph{box
set}) is
\[
   M(\fa,R)=\{z\in\fa:\ |\sigma z|\le R_\sigma\ \text{for every place $\sigma$ of $K$}\}
   \subset\C .
\]

With $\KR=K\otimes_\Q\R=\prod_\sigma K_\sigma=\C^e\times(\R^2)^l\times(\C^2)^s$ and
\[
  \sB(R)=\{w\in\KR:\ |w_\sigma|\le R_\sigma\ \forall\sigma\},\qquad
  x(R)=\prod_\sigma R_\sigma^{\,n_\sigma},\qquad
  \vol\sB(R)=\pi^{e+2s}\,4^{l}\,x(R),
\]
we have $M(\fa,R)=\fa\cap\sB(R)$; the covolume of $\fa$ in $\KR$ is
$\covol(\fa)=2^{-e-2s}\sqrt{|d_K|}\,N\fa$, where $d_K$ is the discriminant of $K$.

\subsection{Norms, types, pairing}

Norms of ideals written $N\fc$ without a subscript are absolute norms, for ideals of
$K$ and of $F$; $N_{K/F}\fc$ is the relative norm of an ideal. $\mu_K$ is the group of
roots of unity of $K$, $w_K=|\mu_K|$, $U=\cO_F^\times$, $U^1=\{u\in\cO_K^\times:\ u\,\tau u=1\}$ is the group of relative units of norm $1$, and $h=h_F$ and $h_K$ are class
numbers. Constants $C,c>0$ depend only on $K$ and $\fa$ unless indices say otherwise.

\paragraph{The norm at infinity.} $\FR=F\otimes_\Q\R=\R^{e+l}\times\C^s$, with Lebesgue
measure, and
\[
  \bN\colon\KR\to\FR,\qquad \bN(w)_\rho=|w_{\sigma_\rho}|^2\ \ (\rho\ \text{Euclidean}),
  \qquad \bN(w)_\rho=w_{\sigma_\rho}w_{\sigma'_\rho}\ \ (\text{otherwise}).
\]
For $z\in K$, $\bN(z)=N(z)$ under the embeddings $K\subset\KR$, $F\subset\FR$. The
automorphism $\tau$ extends to $\KR$: it is complex conjugation on the factor
$\C$ at a Euclidean place and exchanges the coordinates $\sigma_\rho,\sigma'_\rho$
elsewhere; $\bN(w)=w\,\tau w$. For $c>0$ let $\sB_c=\sB((c,\dots,c))$ and
\[
  \fT_c=\bN(\sB_{\sqrt c})=[0,c]^e\times[-c,c]^l\times\{v\in\C:|v|\le c\}^s,\qquad
  \vol\fT_c=c^{g}\,2^l\,\pi^s .
\]
For $\eta_0>0$ let $\fT_c^{\eta_0}$ be the set of $t\in\fT_c$ with $|t_\rho|\ge\eta_0$ at
every place $\rho$ that is not Euclidean, and let
$\FR^\circ=\{t\in\FR:\ t_\rho>0\ (\rho\ \text{Euclidean}),\ t_\rho\ne0\
(\text{otherwise})\}$.

\paragraph{Ideals and fibres.} Let $\fn_0=N_{K/F}\fa$, with
$\covol(\fn_0)=2^{-s}\sqrt{|d_F|}\,N\fa$ in $\FR$; thus
\begin{equation}\label{nc:eq:covolratio}
   \frac{\covol(\fa)}{\covol(\fn_0)}=2^{-e-s}\sqrt{|d_F|\,N\fd}.
\end{equation}
For $\nu\in\fn_0\setminus\{0\}$ let $\fm_\nu=\nu\fn_0^{-1}$, an integral ideal of $F$.
Put
\[
  \cN_\fa=\{N(y):\ y\in\fa,\ y\ne0\},\qquad\Phi_\nu=\Phi^\fa_\nu=\{d\in\fa:\ N(d)=\nu\},
  \qquad r_*(\nu)=|\Phi_\nu/U^1| .
\]
Elements of $\cN_\fa$ lie in $\FR^\circ$. $\Phi_\nu$ is stable under $U^1$ and
$r_*(\nu)$ is finite (Lemma~\ref{nc:lem:fibre}).

\paragraph{Types.} For radii $R$ let $X_\rho=X_\rho(R)$ be $R_{\sigma_\rho}^2$ at
Euclidean places and $R_{\sigma_\rho}R_{\sigma'_\rho}$ at the others; then
$x(R)=\prod_\rho X_\rho^{\,n_\rho}$. For $w\in\KR$ write $w/R=(w_\sigma/R_\sigma)_\sigma$.
The \emph{type of $\nu\in F^\times$ at scale $R$} is
\[
   t_R(\nu)=\bigl(\rho(\nu)/X_\rho\bigr)_\rho\in\FR ;\qquad
   t_R(N(d))=\bN(d/R)\quad(d\in K^\times).
\]
We write $\sa(x)=x/\sqrt{\log x}$; this is the unit in which norms are counted.

\paragraph{Pairing.} For $\theta,z\in\KR$ let
$\ip\theta z=\Tr_{\KR/\R}(\theta z)=\sum_{\sigma\ \mathrm{real}}\theta_\sigma z_\sigma
+\sum_{\sigma\ \mathrm{complex}}2\re(\theta_\sigma z_\sigma)$, and $e(t)=e^{2\pi it}$. It
is a nondegenerate symmetric bilinear form with $\ip\theta{xy}=\ip{\theta x}{y}$. (There
is no conjugation in it, unlike in Section~\ref{sec:gauss}; with $\tau$ exchanging
coordinates a conjugated form is not convenient.) The dual lattice of a fractional ideal $\fb$ is
$\fb^*=\{\theta:\ip\theta z\in\Z\ \forall z\in\fb\}=(\fb\,\mathfrak D_K)^{-1}$, with
$\mathfrak D_K$ the different, and $(\fc\fb)^*=\fc^{-1}\fb^*$. $\T_\fa=\KR/\fa^*$ carries
its Haar probability measure. For $t\in K$ let
$\ff_\fa(t)=\{x\in\cO_K:\ xt\in\fa^*\}$, an integral ideal; the character
$y\mapsto e(\ip ty)$ of $\fa$ is trivial on $\fc\fa$ if and only if $\ff_\fa(t)\mid\fc$,
and the positive integer $n=N\ff_\fa(t)$ satisfies $nt\in\fa^*$. For $Q,\sK\ge1$ and radii
$Y$ the \emph{major arcs} are
\begin{equation}\label{nc:eq:major}
  \fM_\fa(Q,\sK;Y)=\Bigl\{\theta\in\KR:\ \exists\,t\in K,\ N\ff_\fa(t)\le Q,\
  |\theta_\sigma-\sigma(t)|\le\frac{\sK}{Y_\sigma}\ \text{for all}\ \sigma\Bigr\},
\end{equation}
a set invariant under translation by $\fa^*$. (For a complex place, $\sigma(t)$ is the
value of the chosen embedding; closeness is required at every place.)

\subsection{Units, balanced radii}\label{nc:sub:units}

For $\epsilon\in\cO_K^\times$ and radii $R$ let
$\epsilon R=(|\sigma\epsilon|R_\sigma)_\sigma$; then $x(\epsilon R)=x(R)$. Multiplication
by $\epsilon$ maps $\fa$ onto $\fa$,
$M(\fa,R)$ onto $M(\fa,\epsilon R)$, $\Phi_\nu$ onto $\Phi_{N(\epsilon)\nu}$, leaves
$\fm_\nu$ and all $|t_\rho|$ unchanged ($|t_{\epsilon R}(N(\epsilon)\nu)_\rho|=
|t_R(\nu)_\rho|$), and
\begin{equation}\label{nc:eq:equiv}
   \theta\in\fM_\fa(Q,\sK;\epsilon R)\iff\theta\epsilon\in\fM_\fa(Q,\sK;R),
\end{equation}
because $\ff_\fa(t\epsilon)=\ff_\fa(t)$. By Dirichlet's unit theorem for $K$ the vectors
$(\log|\sigma\epsilon|)_\sigma$ form a lattice of full rank in
$\{v:\sum_\sigma n_\sigma v_\sigma=0\}$. Hence there is $c_K\ge1$ such that every $R$ is
of the form $\epsilon R'$ with $R'$ \emph{balanced}:
\begin{equation}\label{nc:eq:balanced}
   c_K^{-1}\varrho\le R'_\sigma\le c_K\,\varrho\quad\text{for all }\sigma,\qquad
   \varrho=x(R)^{1/2g}.
\end{equation}
(The sign of $\rho(N(\epsilon))$ at a Lorentzian place, and its argument at a
complex place, are arbitrary; statements about types that are not invariant under
changes of sign or argument are therefore made for balanced radii only.)

\subsection{Positions and the orbit count}\label{nc:sub:pos}

\begin{lemma}\label{nc:lem:U1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $u\in U^1$: $|\sigma_\rho u|=1$ at Euclidean places and
$|\sigma_\rho u|\,|\sigma'_\rho u|=1$ at the others. The map
$\pos\colon U^1\to\R^k$, $\pos(u)=(\log|\sigma_\rho u|)_{\rho\ \text{not Euclidean}}$, has
kernel $\mu_K$, and $\Lambda=\pos(U^1)$ is a lattice of full rank in $\R^k$.
\item Let $K^1_\R=\{w\in\KR:\bN(w)=1\}\cong(S^1)^e\times(\R^\times)^l\times(\C^\times)^s$.
Then $U^1$ is a discrete subgroup of $K^1_\R$ with compact quotient.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $u\,\tau u=1$ and $\sigma_\rho\tau=\overline{\sigma_\rho}$ at Euclidean places,
$\sigma_\rho\tau=\sigma'_\rho$ at the others. An element of the kernel is an algebraic
integer all of whose conjugates have absolute value $1$, a root of unity (Kronecker).
The norm $N\colon\cO_K^\times\to U$ has image of finite index (it contains $U^2$) and
kernel $U^1$, so by Dirichlet's theorem
$\operatorname{rank}U^1=(e+2l+2s-1)-(e+l+s-1)=k$. The image of $\cO_K^\times$ under
$\epsilon\mapsto(\log|\sigma\epsilon|)_\sigma$ is discrete, hence so is $\Lambda$, which
has rank $k$. (b) Extend $\pos$ to $K^1_\R$ by the same formula; it is a continuous
surjection onto $\R^k$ with compact kernel, and $\Lambda$ is cocompact in $\R^k$.
\end{proof}

For $w\in\KR$ with $\bN(w)_\rho\ne0$ at all places that are not Euclidean, the
\emph{position} of $w$ is
\[
  p(w)=\bigl(\log|w_{\sigma_\rho}|-\tfrac12\log|\bN(w)_\rho|\bigr)_\rho\in\R^k,\qquad
  p(wu)=p(w)+\pos(u)\quad(u\in K^1_\R).
\]
Fix $C_\Lambda>0$ such that every class of $\R^k/\Lambda$ has a representative of
sup-norm at most $C_\Lambda$. We call $w$ \emph{reduced} if $\|p(w)\|_\infty\le
C_\Lambda$. Every orbit $wU^1$ contains a reduced element, and for reduced $w$
\begin{equation}\label{nc:eq:reducedsize}
  e^{-C_\Lambda}\sqrt{|\bN(w)_\rho|}\ \le\ |w_{\sigma_\rho}|,\,|w_{\sigma'_\rho}|\ \le\
  e^{C_\Lambda}\sqrt{|\bN(w)_\rho|}\qquad(\rho\ \text{not Euclidean}).
\end{equation}
Reducedness of $d/R$ depends on $R$.

\begin{lemma}[Orbit count]\label{nc:lem:orbit}
There is $C'_\Lambda$, depending on $\Lambda$ only, with the following property. Let $Y$
be radii and $w_0\in\KR$ such that $t=\bN(w_0/Y)$ has $t_\rho\ne0$ at every place $\rho$ that is
not Euclidean. Then, with $w_K=|\mu_K|$,
\[
  \#\bigl(w_0U^1\cap\sB(Y)\bigr)\ \le\ w_K\,C'_\Lambda\prod_{\rho\ \text{not Euclidean}}
  \Bigl(1+\log^+\frac1{|t_\rho|}\Bigr),
\]
and the left side is $0$ if some $|t_\rho|>1$. In particular, for $c\ge1$, radii $R$,
$\nu\in\cN_\fa$ with $t_R(\nu)\in\fT_{c^2}^{\eta_0}$:
\begin{equation}\label{nc:eq:Lc}
  \#\bigl(\Phi_\nu\cap\sB(cR)\bigr)\le L_c(\eta_0)\,r_*(\nu),\qquad
  L_c(\eta_0):=w_K\,C'_\Lambda\bigl(1+\log(c^2/\eta_0)\bigr)^k .
\end{equation}
\end{lemma}

\begin{proof}
Write $w_0=(w_{0,\sigma})_\sigma$. For $u\in U^1$ the conditions
$|w_{0,\sigma_\rho}||\sigma_\rho u|\le Y_{\sigma_\rho}$ and
$|w_{0,\sigma'_\rho}||\sigma_\rho u|^{-1}\le Y_{\sigma'_\rho}$ confine $\pos(u)_\rho$ to an
interval of length $\log(Y_{\sigma_\rho}Y_{\sigma'_\rho}/|\bN(w_0)_\rho|)=\log(1/|t_\rho|)$,
empty if $|t_\rho|>1$. The number of points of the lattice $\Lambda$ in a box with sides
$a_\rho\ge0$ is at most $C'_\Lambda\prod_\rho(1+a_\rho)$, and $\pos$ is $w_K$-to-one. For
\eqref{nc:eq:Lc} apply this to each of the $r_*(\nu)$ orbits with $Y=cR$, for which
$\bN(d/Y)=t_R(\nu)/c^2$.
\end{proof}

\subsection{Cited theorems}\label{nc:sub:cited}

\begin{description}[leftmargin=1.5em,itemsep=3pt]
\item[(H) Hecke.] Let $k_0$ be a number field ($F$ or $K$). A
\emph{Gr\"ossencharacter of $k_0$ modulo an integral ideal $\fm$} is a character
$\omega$ of the group $I^\fm$ of fractional ideals prime to $\fm$ such that
$\omega((\alpha))=\omega_f(\alpha)\,\omega_\infty(\alpha)$ for all integers $\alpha$ prime
to $\fm$, with $\omega_f$ a character of $(\cO/\fm)^\times$ and $\omega_\infty$ a
continuous character of $(k_0\otimes\R)^\times$. If $\omega$ is not of the form
$\fc\mapsto N\fc^{\,it}$ on $I^\fm$, then $L(s,\omega)$ extends to an entire function
without zeros on $\re s=1$; $\zeta_{k_0}$ has a simple pole at $1$ and no zero on
$\re s=1$. Consequently
\begin{equation}\label{nc:eq:PIT}
   \#\{\fP:\ N\fP\le y\}\sim\frac{y}{\log y},\qquad
   \sum_{N\fP\le y,\ \fP\nmid\fm}\omega(\fP)=o\Bigl(\frac{y}{\log y}\Bigr)\quad
   (\omega\ne N^{it}),
\end{equation}
the sums over prime ideals. Sources: Hecke \cite{hecke}; Neukirch
\cite[Ch.~VII, \S6, \S8]{neukirch}; Lang \cite[Ch.~XV]{lang-ant}. We use it only for the
characters of the class group of $K$, where it is the prime ideal theorem in ideal
classes.
\item[(M) Mertens' theorem for $K$.] $\sum_{N\fP\le y}1/N\fP=\log\log y+O_K(1)$ for
$y\ge3$ \cite{rosen}; and \textbf{(M$_\Q$)}: $\sum_{p\le y}1/p=\log\log y+B+O(1/\log y)$
with a constant $B$, and $\prod_{p\le y}(1-1/p)\ge c/\log y$, for $y\ge2$. The remainder
$O(1/\log y)$ is needed: the block sieve of Section~\ref{nc:sec:sieve} chooses its
constant $w_0$ so that $\sum_{w\le p\le w^2}1/p+6/\sqrt w\le1$ for all $w\ge w_0$, and this
is possible because the sum tends to $\log2<1$ as $w\to\infty$.
\item[(RB) Reduced bases.] Every lattice $\Lambda\subset\R^n$ has a basis
$b_1,\dots,b_n$ with $\prod_k|b_k|\le C_n\covol(\Lambda)$ (Hermite; for instance an
LLL-reduced basis has $C_n=2^{n(n-1)/4}$, \cite[Proposition~1.6]{lll}).
\item[(H90)] Hilbert's Theorem~90 for the quadratic extension $K/F$: every $s\in K$ with
$s\,\tau s=1$ is of the form $\tau u/u$ with $u\in K^\times$.
\item[(Kr) Kronecker.] An algebraic integer all of whose conjugates have absolute
value $1$ is a root of unity.
\end{description}

\section{The algebra of the fibres modulo \texorpdfstring{$U^1$}{U1}}\label{nc:sec:alg}

For a CM field $U^1=\mu_K$ is finite, and the statements below say that certain maps
on $\Phi_\nu$ are $w_K$-to-one. In general they are bijections on $\Phi_\nu/U^1$. The
point specific to fields that are not CM is the choice of reduced representatives in
Lemma~\ref{nc:lem:reduced}.

Let $K^1=\{s\in K:\ s\,\tau s=1\}$, so that $U^1=K^1\cap\cO_K^\times$. For a prime $\fp$
of $F$ that splits in $K$ we write $\fp\cO_K=\fP\,\tP$. Let $\cJ$ be the group of
fractional ideals $\fJ$ of $K$ with $N_{K/F}\fJ=(1)$, $\cP^1=\{(s):s\in K^1\}\subseteq\cJ$
and $\cG=\cJ/\cP^1$. For an integral ideal $\fm$ of $F$ let $\mathsf p_{\rm s}(\fm)$ be the
number of split primes dividing $\fm$.

\begin{lemma}\label{nc:lem:fibre}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K^1=\{\tau u/u:\ u\in K^\times\}$, and for $s\in K^1$ the ideal $(s)$ has the form
$\prod_{\fp\ \mathrm{split}}(\tP/\fP)^{k_\fp}$. The group $\cJ$ is free abelian on the
ideals $\tP/\fP$, $\fp$ split, and $\cG$ is finite, $|\cG|\le h_K$.
\item \textup{(The fibre as a set of ideals.)} Let $\nu\in\cN_\fa$, $d_0\in\Phi_\nu$, and
let $(a_\fp,b_\fp)$ be the exponents of $\fP,\tP$ in the integral ideal $(d_0)\fa^{-1}$,
for each split $\fp$; thus $a_\fp+b_\fp=v_\fp(\fm_\nu)$. Then $\Phi_\nu$ is stable under
$U^1$, $U^1$ acts freely on it, and $dU^1\mapsto(d/d_0)$ is a bijection from
$\Phi_\nu/U^1$ onto
\[
   \Bigl\{\fJ=\prod_{\fp\ \mathrm{split}}(\tP/\fP)^{k_\fp}:\ -b_\fp\le k_\fp\le a_\fp\
   \text{for all}\ \fp,\ \ \fJ\in\cP^1\Bigr\}.
\]
In particular $r_*(\nu)=|\Phi_\nu/U^1|$ is finite, and
$r_*(\nu)\le\prod_\fp(v_\fp(\fm_\nu)+1)$.
\item \textup{(Lemma G.)} $r_*(\nu)\ \ge\ 2^{\,\mathsf p_{\rm s}(\fm_\nu)-|\cG|^2}$ for every
$\nu\in\cN_\fa$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first statement is (H90) for $K/F$. If $s\,\tau s=1$ then $(s)\,\tau(s)=(1)$; a
prime $\fP$ of $K$ above an inert or ramified prime of $F$ satisfies $\tP=\fP$, so its
exponent in $(s)$ is $0$, and at a split prime the exponents at $\fP$ and $\tP$ are
opposite. The same argument describes $\cJ$. The homomorphism $\fc\mapsto\tau\fc/\fc$
from the group of all fractional ideals of $K$ to $\cJ$ is surjective and maps principal
ideals into $\cP^1$, so $\cG$ is a quotient of the class group.
(b) $N(du)=N(d)$ for $u\in U^1$, and $K$ is a field. An element $d\in K$ lies in
$\Phi_\nu$ if and only if $s=d/d_0\in K^1$ and $(d)\fa^{-1}=(d_0)\fa^{-1}(s)$ is integral.
By (a), $(s)=\prod(\tP/\fP)^{k_\fp}$, and integrality means $a_\fp-k_\fp\ge0$ and
$b_\fp+k_\fp\ge0$. The ideal $(s)$ determines $s$ up to $\cO_K^\times\cap K^1=U^1$.
(c) For a split $\fp$ let $\gamma_\fp\in\cG$ be the class of $\tP/\fP$. With the
notation of (b), for each split $\fp\mid\fm_\nu$ one of $a_\fp,b_\fp$ is positive. Let
$\kappa_\fp=1$ if $a_\fp\ge1$ and $\kappa_\fp=-1$ otherwise, and
$g_\fp=\gamma_\fp^{\kappa_\fp}\in\cG$. For a set $T$ of split primes dividing $\fm_\nu$
the ideal $\fJ_T=\prod_{\fp\in T}(\tP/\fP)^{\kappa_\fp}$ satisfies the inequalities of
(b); different sets give different ideals; and $\fJ_T\in\cP^1$ if and only if
$\prod_{\fp\in T}g_\fp=1$ in $\cG$. Group the primes according to the value
$h=g_\fp\in\cG$: let $n_h$ be the number of primes with value $h$ and $m_h$ the order of
$h$. If $|T\cap\{g_\fp=h\}|\equiv0\pmod{m_h}$ for every $h$, then $\prod_Tg_\fp=1$. The
number of subsets of an $n$-element set whose cardinality is divisible by $m$ is at
least $2^{n-m+1}$ (if $n\ge m-1$: choose the intersection with the last $n-m+1$
elements freely and complete it by a subset of the first $m-1$ elements of the right
cardinality modulo $m$; if $n<m-1$ the empty set is one). Hence the number of admissible
$T$ is at least $\prod_h2^{n_h-m_h+1}\ge2^{\mathsf p_{\rm s}(\fm_\nu)-|\cG|^2}$, since
there are at most $|\cG|$ values $h$ and $m_h\le|\cG|$. Each admissible ideal is one
orbit.
\end{proof}

\paragraph{Window primes.} Let $\cP_{\rm pr}$ be the set of split primes $\fp$ of $F$
such that $\fP$ is a principal ideal (then so is $\tP$). By (H) for the characters of
the class group of $K$, the prime ideals of $K$ in the principal class have density
$1/h_K$ among all prime ideals; all but $O(\sqrt y)$ of the prime ideals of $K$ of norm
at most $y$ lie above split primes of $F$ and have the same norm as the prime below; and
they come in pairs $\fP,\tP$. With (M) this gives
\begin{equation}\label{nc:eq:Ppr}
  \#\{\fp\in\cP_{\rm pr}:\ N\fp\le y\}\sim\frac{y}{2h_K\log y},\qquad
  \sum_{\fp\ \mathrm{split},\ N\fp\le y}\frac1{N\fp}=\frac12\log\log y+O_K(1)\quad(y\ge3).
\end{equation}
(The primes of $K$ which do not lie above split primes of $F$ are finitely many ramified
ones and primes of norm $N\fp^2$ above inert $\fp$, which contribute a convergent sum.)
For each $\fp\in\cP_{\rm pr}$ fix a
generator $\varpi_\fp$ of $\fP$ and put $\pi_\fp=N(\varpi_\fp)\in F$, a generator of
$\fp$. (At a Euclidean place $\rho(\pi_\fp)>0$; at the other places its sign or argument
is whatever it is.) A \emph{window} is a finite set $\cW\subset\cP_{\rm pr}$ of primes
with $P_1\le N\fp\le P_2$, where $P_1\ge5$; its \emph{mass} is
$\vk=\sum_{\fp\in\cW}1/N\fp$. By \eqref{nc:eq:Ppr}, for every $P_1$ and every $\vk_0$ there is
a window with $\vk\ge\vk_0$. For $\nu\in\cN_\fa$ put
\[
   \nu_1=\prod_{\fp\in\cW}\pi_\fp^{\,v_\fp(\fm_\nu)},\qquad\nu_2=\nu/\nu_1 .
\]
We write $\Phi^\cO_m=\{x\in\cO_K:N(x)=m\}$ and $\varpi^{(+)}=\varpi$,
$\varpi^{(-)}=\tau\varpi$.

\begin{lemma}[Window factorisation with reduced representatives]\label{nc:lem:reduced}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu_1\in N(\cO_K)$, $\nu_2\in\cN_\fa$, and $\fm_{\nu_2}$ is prime to $\cW$. The
map $\nu\mapsto(\nu_1,\nu_2)$ is a bijection from $\cN_\fa$ onto the set of pairs
$(m,\nu_2)$ with $m=\prod_{\fp\in\cW}\pi_\fp^{e_\fp}$, $e_\fp\ge0$, and
$\nu_2\in\cN_\fa$ with $\fm_{\nu_2}$ prime to $\cW$.
\item If $m=\prod_{\fp\in T}\pi_\fp$ with $T\subseteq\cW$, then $\Phi^\cO_m$ is the union
of exactly $2^{|T|}$ orbits of $U^1$, namely the orbits of the products
$\prod_{\fp\in T}\varpi_\fp^{(\pm)}$ with independent signs.
\item For $m$ as in \textup{(b)} let $\cX_m\subset\Phi^\cO_m$ consist of one
\emph{reduced} element of each of the $2^{|T|}$ orbits
\textup{(}Section~\ref{nc:sub:pos}\textup{)}. Then for every $\nu_2\in\cN_\fa$ with
$\fm_{\nu_2}$ prime to $\cW$
\begin{equation}\label{nc:eq:21}
  \cX_m\times\Phi^\fa_{\nu_2}\to\Phi^\fa_{m\nu_2},\quad(x,y)\mapsto xy,\quad
  \text{is a bijection},\qquad r_*(m\nu_2)=2^{|T|}\,r_*(\nu_2),
\end{equation}
and for every $x\in\cX_m$
\begin{equation}\label{nc:eq:22}
  |\sigma_\rho x|=\sqrt{\rho(m)}\ \ (\rho\ \text{Euclidean}),\qquad
  \frac{\sqrt{|\rho(m)|}}{e^{C_\Lambda}}\le|\sigma x|\le e^{C_\Lambda}\sqrt{|\rho(m)|}\ \
  (\sigma\mid\rho\ \text{not Euclidean}).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $d\in\Phi_\nu$ write $(d)\fa^{-1}=\fB_1\fB_2$ with
$\fB_1=\prod_{\fp\in\cW}\fP^{a_\fp}\tP^{\,b_\fp}$ the part at the primes above $\cW$; then
$x_0=\prod_{\cW}\varpi_\fp^{a_\fp}(\tau\varpi_\fp)^{b_\fp}$ generates $\fB_1$,
$N(x_0)=\nu_1$, and $y_0=d/x_0\in\fa\fB_2\subseteq\fa$ has $N(y_0)=\nu_2$ and
$(y_0)\fa^{-1}=\fB_2$ prime to $\cW$. The inverse map is $(m,\nu_2)\mapsto m\nu_2$, which lies in $\cN_\fa$ because $m=N(x)$
with $x\in\cO_K$ and $x\fa\subseteq\fa$; and $v_\fp(\fm_{m\nu_2})=e_\fp$ for
$\fp\in\cW$.

(b) If $x\in\cO_K$ and $N(x)=m$ then $(x)\,\tau(x)=m\cO_K=\prod_{T}\fP\,\tP$, so $(x)$
is one of the $2^{|T|}$ ideals $\prod_T\fP^{(\pm)}$ ($\fP^{(+)}=\fP$, $\fP^{(-)}=\tP$);
these are different, each is generated by the corresponding product
$x_\pm=\prod_T\varpi_\fp^{(\pm)}$, of norm $m$, and $x=x_\pm u$ with
$u\in\cO_K^\times$, $N(u)=1$.

(c) Let $d\in\Phi_{m\nu_2}$ and $(d)\fa^{-1}=\fB_1\fB_2$ as in (a). $\fB_1$ is one of the
$2^{|T|}$ ideals of (b), so $\fB_1=(x)$ for exactly one $x\in\cX_m$; and
$y=d/x\in\fa\fB_2\subseteq\fa$ has $N(y)=\nu_2$. Conversely, for $x\in\cX_m$ and
$y\in\Phi_{\nu_2}$ we have $xy\in\fa$ and $N(xy)=m\nu_2$, and $x$ is recovered from $xy$
as the element of $\cX_m$ that generates the part of $(xy)\fa^{-1}$ above $\cW$, because
$(y)\fa^{-1}$ is prime to $\cW$ (its relative norm $\fm_{\nu_2}$ is). So the map is a
bijection. It commutes with multiplication of $y$ by $U^1$; hence $\Phi_{m\nu_2}$ is the
disjoint union of the $2^{|T|}$ sets $x\Phi_{\nu_2}$, each stable under $U^1$ with
$r_*(\nu_2)$ orbits. Finally \eqref{nc:eq:22} is \eqref{nc:eq:reducedsize} for $w=x$, with
$\bN(x)=N(x)=m$, and $|\sigma_\rho x|^2=\rho(m)$ at Euclidean places.
\end{proof}

The point of \eqref{nc:eq:22} is that the size of every conjugate of the representatives is
controlled by $m$ and $K$ alone. A generator of $\prod_T\fP^{(\pm)}$ chosen without
care could have conjugates $|\sigma x|$ and $|\sigma'x|$ of very different sizes.

For a window $\cW$ of mass $\vk$ let
\[
  \cG_\cW=\Bigl\{m=\prod_{\fp\in T}\pi_\fp:\ T\subseteq\cW,\ \vk/4\le|T|\le4\vk\Bigr\},
\]
fix sets $\cX_m$ as in Lemma~\ref{nc:lem:reduced}(c) for $m\in\cG_\cW$, and let
$\cB_\cW=\{x-x':\ x\ne x'\in\cX_m,\ m\in\cG_\cW\}$, a finite set of nonzero elements
of $\cO_K$ that depends only on the window and the choices. Put
\begin{equation}\label{nc:eq:windowconst}
\begin{gathered}
  b_-=\min_{b\in\cB_\cW,\ \sigma}|\sigma b|>0,\qquad N_+=\max_{b\in\cB_\cW}|N_{K/\Q}(b)|,\\
  m_+=\max_{m\in\cG_\cW,\ \rho}|\rho(m)|,\qquad N_0=\max_{m\in\cG_\cW}|N_{F/\Q}(m)|.
\end{gathered}
\end{equation}

\section{A sieve for split primes, and exponential sums over sifted ideal lattices}
\label{nc:sec:sieve}

\subsection{A block sieve}

The following two lemmas are a form of the Brun--Hooley sieve \cite{hooley}. They are purely
combinatorial and are stated for an abstract finite set of ``primes''.

\begin{lemma}[Combinatorial inequalities]\label{cm:lem:comb}
Let $\cQ=\cQ_0\sqcup\cQ_1\sqcup\dots\sqcup\cQ_r$ be a finite set partitioned into
blocks, and let $k_0,\dots,k_r$ be integers such that $k_0\ge|\cQ_0|$ and
$k_1,\dots,k_r\ge0$ are even. For a subset $\cD\subseteq\cQ$ put
$\omega_j=|\cD\cap\cQ_j|$ and
\[
  u_j=\sum_{T\subseteq\cD\cap\cQ_j,\ |T|\le k_j}(-1)^{|T|},\qquad
  \vartheta^+(\cD)=\prod_{j=0}^ru_j,\qquad
  \cE(\cD)=\sum_{l=1}^r\binom{\omega_l}{k_l+1}\prod_{j\ne l}u_j .
\]
Then $u_j\ge0$ for all $j$, and
\begin{equation}\label{cm:eq:comb}
   0\ \le\ \vartheta^+(\cD)-1[\cD=\emptyset]\ \le\ \cE(\cD).
\end{equation}
Moreover $\vartheta^+(\cD)=\sum_{T\subseteq\cD}c^+_T$ and
$\cE(\cD)=\sum_{T\subseteq\cD}c^{\cE}_T$ with coefficients
$c^+_T,c^{\cE}_T\in\{-1,0,1\}$ that depend on $T$ and the data $(\cQ_j,k_j)$ only, not on
$\cD$, and that vanish unless $|T\cap\cQ_j|\le k_j+1$ for all $j\ge1$.
\end{lemma}

\begin{proof}
For integers $\omega\ge1$ and $k\ge0$,
$\sum_{i\le k}(-1)^i\binom\omega i=(-1)^k\binom{\omega-1}k$. Hence, for $j\ge1$ ($k_j$
even), $u_j=1$ if $\omega_j=0$ and $u_j=\binom{\omega_j-1}{k_j}\ge0$ otherwise; in both
cases, with $x_j=1[\omega_j=0]$,
\[
   0\le u_j-x_j\le\binom{\omega_j}{k_j+1},
\]
because $\binom{\omega-1}{k}\le\binom{\omega-1}{k}+\binom{\omega-1}{k+1}=\binom{\omega}{k+1}$.
For $j=0$ the sum defining $u_0$ is not truncated and $u_0=x_0$. Now
$1[\cD=\emptyset]=\prod_jx_j$ and $0\le x_j\le u_j$, so by telescoping
\[
  0\le\prod_ju_j-\prod_jx_j=\sum_{l=0}^r(u_l-x_l)\prod_{j<l}x_j\prod_{j>l}u_j
  \le\sum_{l=1}^r\binom{\omega_l}{k_l+1}\prod_{j\ne l}u_j .
\]
Expanding the products: $\vartheta^+(\cD)=\sum_T(-1)^{|T|}$ over the $T\subseteq\cD$ with
$|T\cap\cQ_j|\le k_j$ for all $j$; and, since $\binom{\omega_l}{k_l+1}$ is the number of
subsets of $\cD\cap\cQ_l$ with $k_l+1$ elements,
$\cE(\cD)=\sum_T(-1)^{|T|-k_l-1}$ over the $T\subseteq\cD$ for which there is an index
$l\ge1$ with $|T\cap\cQ_l|=k_l+1$ and $|T\cap\cQ_j|\le k_j$ for $j\ne l$; the index $l$
is determined by $T$.
\end{proof}

\begin{lemma}[Main terms]\label{cm:lem:mainterms}
In the situation of Lemma~\ref{cm:lem:comb} let $g\colon\cQ\to[0,1)$, and for
$T\subseteq\cQ$ put $g(T)=\prod_{\fp\in T}g(\fp)$. Let
\[
  V_j=\prod_{\fp\in\cQ_j}(1-g(\fp)),\quad V=\prod_jV_j,\quad
  G_j=\sum_{\fp\in\cQ_j}g(\fp),\quad
  \Lambda=\sum_{j=1}^r\frac{G_j^{\,k_j+1}}{(k_j+1)!\,V_j}.
\]
Then
\[
  V\ \le\ \sum_{T\subseteq\cQ}c^+_T\,g(T)\ \le\ V\,(1+\Lambda e^{\Lambda}),\qquad
  0\ \le\ \sum_{T\subseteq\cQ}c^{\cE}_T\,g(T)\ \le\ V\,\Lambda e^{\Lambda}.
\]
\end{lemma}

\begin{proof}
Let $\cD$ be the random subset of $\cQ$ that contains each $\fp$ independently with
probability $g(\fp)$. For fixed $T$, $\mathbb P(T\subseteq\cD)=g(T)$, so
$\E\,\vartheta^+(\cD)=\sum_Tc^+_Tg(T)$ and $\E\,\cE(\cD)=\sum_Tc^{\cE}_Tg(T)$. The
blocks are independent, so with $U_j=\E u_j$ and
$e_j=\E\binom{\omega_j}{k_j+1}=\sum_{T\subseteq\cQ_j,|T|=k_j+1}g(T)\le G_j^{k_j+1}/(k_j+1)!$
we get $\E\vartheta^+=\prod_jU_j$ and $\E\,\cE=\sum_{l\ge1}e_l\prod_{j\ne l}U_j$. Taking
expectations in $0\le u_j-x_j\le\binom{\omega_j}{k_j+1}$ gives $V_j\le U_j\le V_j+e_j$,
and $U_0=V_0$. Therefore
$V\le\prod_jU_j\le V\prod_{j\ge1}(1+e_j/V_j)\le Ve^\Lambda\le V(1+\Lambda e^\Lambda)$ and
$0\le\sum_le_l\prod_{j\ne l}U_j\le V\sum_l(e_l/V_l)\prod_{j\ne l}(1+e_j/V_j)\le
V\Lambda e^\Lambda$.
\end{proof}

We now specialise. For a finite set $\cQ$ of split primes of $F$ and
$y\in\fa\setminus\{0\}$ let
\[
  \cD(y)=\{\fp\in\cQ:\ \fp\mid\fm_{N(y)}\},\qquad\rho_\cQ(y)=1[\cD(y)=\emptyset],\qquad
  V_\cQ=\prod_{\fp\in\cQ}\Bigl(1-\frac1{N\fp}\Bigr)^2,
\]
and $\rho_\cQ(0)=0$. For a split prime, $\fp\mid\fm_{N(y)}$ if and only if
$y\in\fP\fa\cup\tP\fa$, and the density of this set in $\fa$ is
\begin{equation}\label{cm:eq:gdef}
   g(\fp)=\frac2{N\fp}-\frac1{N\fp^2}=1-\Bigl(1-\frac1{N\fp}\Bigr)^2\in(0,1).
\end{equation}
Each rational prime has at most $g$ primes of $F$ above it. Hence
\begin{equation}\label{cm:eq:Vlower}
   V_\cQ\ \ge\ \prod_{p\le z}\Bigl(1-\frac1p\Bigr)^{2g}\ \ge\ c\,(\log2z)^{-2g}
   \qquad\text{if all primes of}\ \cQ\ \text{have norm at most}\ z,
\end{equation}
by (M$_\Q$). Let $w_0\ge4$ be an absolute constant such that
$\sum_{w\le p\le w^2}1/p+6/\sqrt w\le1$ for all real $w\ge w_0$; it exists by (M$_\Q$),
since $\log2<1$. For an even integer $b\ge2$ let
\begin{equation}\label{cm:eq:Lambdab}
   \Lambda_g(b)=e^{3g}\sum_{n>b}\frac{(2g)^n}{n!},\qquad
   \epsilon_b=\Lambda_g(b)\,e^{\Lambda_g(b)},\qquad \gamma_b=\frac1{50\,(2b+6)} .
\end{equation}
Then $\epsilon_b\to0$ as $b\to\infty$; more precisely, since $(2g)^n/n!\le2^{-n}$ for
$n\ge4eg$, for every $\eta\in(0,1)$ there is an even $b\le C_g\log(2/\eta)$ with
$\epsilon_b\le\eta$, and then $\gamma_b\ge c_g/\log(2/\eta)$.

\begin{lemma}[Sieve for split primes]\label{cm:lem:splitsieve}
Let $z\ge2$, let $\cQ$ be a set of split primes of $F$ of norm at most $z$, and let
$b\ge2$ be even. There are coefficients $a^+_\fc,a^{\cE}_\fc\in\{-1,0,1\}$, indexed by the
integral ideals $\fc$ of $\cO_K$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item They vanish unless $\fc$ is a product of prime ideals of $K$ above primes of $\cQ$
and $N\fc\le D_b^2$, where $D_b=w_0^{\,gw_0}\,z^{2b+6}$.
\item For every $y\in\fa\setminus\{0\}$, with
$\vartheta^+(y)=\sum_{\fc:\,y\in\fc\fa}a^+_\fc$ and
$\cE(y)=\sum_{\fc:\,y\in\fc\fa}a^{\cE}_\fc$,
\[
   0\ \le\ \vartheta^+(y)-\rho_\cQ(y)\ \le\ \cE(y).
\]
\item $V_\cQ\le\sum_\fc a^+_\fc/N\fc\le(1+\epsilon_b)V_\cQ$ and
$0\le\sum_\fc a^{\cE}_\fc/N\fc\le\epsilon_bV_\cQ$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Blocks.} Let $z_j=z^{2^{-j}}$ and let $r\ge0$ be the least integer with $z_r<w_0$.
Put $\cQ_0=\{\fp\in\cQ:N\fp<w_0\}$, $k_0=|\cQ_0|$,
$\cQ_1=\{\fp\in\cQ:\max(z_1,w_0)\le N\fp\le z\}$ and, for $2\le j\le r$,
$\cQ_j=\{\fp\in\cQ:\max(z_j,w_0)\le N\fp<z_{j-1}\}$; $k_j=b+2(j-1)$ for $j\ge1$. These
blocks partition $\cQ$. Apply Lemma~\ref{cm:lem:comb} with $\cD=\cD(y)$.

\emph{From sets of primes to ideals.} For a set $T$ of split primes and
$y\in\fa\setminus\{0\}$,
\[
  1[T\subseteq\cD(y)]=\prod_{\fp\in T}\bigl(1_{\fP\fa}+1_{\tP\fa}-1_{\fp\fa}\bigr)(y)
  =\sum_{\fc\in A(T)}\epsilon_\fc\,1_{\fc\fa}(y),
\]
where $A(T)$ is the set of the $3^{|T|}$ ideals $\fc=\prod_{\fp\in T}\fc_\fp$ with
$\fc_\fp\in\{\fP,\tP,\fp\cO_K\}$, and $\epsilon_\fc=(-1)^{\#\{\fp:\fc_\fp=\fp\cO_K\}}$;
we used $\fP\fa\cap\tP\fa=\fp\fa$ and $\fc\fa\cap\fc'\fa=\fc\fc'\fa$ for coprime
integral $\fc,\fc'$. The ideal $\fc$ determines $T$,
$\prod_T N\fp\le N\fc\le\prod_TN\fp^2$, and
$\sum_{\fc\in A(T)}\epsilon_\fc/N\fc=\prod_{\fp\in T}(2/N\fp-1/N\fp^2)=g(T)$. Define
$a^+_\fc=c^+_T\epsilon_\fc$ and $a^{\cE}_\fc=c^{\cE}_T\epsilon_\fc$ for $\fc\in A(T)$,
$T\subseteq\cQ$, and $0$ for all other ideals. Then (ii) is \eqref{cm:eq:comb}, and
$\sum_\fc a^\pm_\fc/N\fc=\sum_Tc^\pm_Tg(T)$, so that (iii) will follow from
Lemma~\ref{cm:lem:mainterms} once we show $\Lambda\le\Lambda_g(b)$.

\emph{The level.} If $c^+_T\ne0$ or $c^{\cE}_T\ne0$ then $|T\cap\cQ_j|\le k_j+1=b+2j-1$
for $j\ge1$, the primes of $\cQ_j$ have norm at most $z_{j-1}$, and $|T\cap\cQ_0|\le
|\cQ_0|\le g\,w_0$ with norms below $w_0$. Hence
\[
  \prod_{\fp\in T}N\fp\ \le\ w_0^{\,gw_0}\prod_{j\ge1}z^{(b+2j-1)2^{-(j-1)}}=w_0^{\,gw_0}z^{2b+6},
\]
because $\sum_{j\ge1}2^{-(j-1)}=2$ and $\sum_{j\ge1}(2j-1)2^{-(j-1)}=6$. This gives (i).

\emph{The quantities $G_j$ and $V_j$ for $j\ge1$.} The norms of the primes of $\cQ_j$ lie
in an interval $[w,w^2]$ with $w=\max(z_j,w_0)\ge w_0$, since $z_{j-1}=z_j^2$. The primes
$\fp$ of $F$ with $N\fp=p$ a rational prime in $[w,w^2]$ contribute at most
$g\sum_{w\le p\le w^2}1/p$ to $\sum1/N\fp$. The primes with $N\fp=p^f\ge w$, $f\ge2$,
contribute at most $g\sum_p\sum_{f\ge2,\,p^f\ge w}p^{-f}$; for $p\ge\sqrt w$ the inner
sum is at most $2p^{-2}$ and $\sum_{p\ge\sqrt w}2p^{-2}\le4/\sqrt w$; for $p<\sqrt w$ the
inner sum is at most $2/w$, and there are at most $\sqrt w$ such $p$. So
$\sum_{\fp\in\cQ_j}1/N\fp\le g(\sum_{w\le p\le w^2}1/p+6/\sqrt w)\le g$ by the choice of
$w_0$, and $G_j\le2g$. Next, $-\log(1-u)\le u+u^2$ for $0\le u\le\frac12$, and
$\sum_{N\fp\ge w_0}N\fp^{-2}\le g\sum_{n\ge w_0}n^{-2}\le2g/w_0\le g/2$, so
$V_j^{-1}=\prod_{\cQ_j}(1-1/N\fp)^{-2}\le\exp(2g+g)=e^{3g}$. Therefore
\[
  \Lambda\le e^{3g}\sum_{j\ge1}\frac{(2g)^{b+2j-1}}{(b+2j-1)!}\le\Lambda_g(b).\qedhere
\]
\end{proof}

\begin{remark}
No hypothesis on the ``dimension'' of the sieve is needed in this form; the price is
the level $z^{2b+6}$ with a large $b$, which is harmless because we sift up to
$z=\sy^{2\gamma}$ with $\gamma$ small.
\end{remark}

\subsection{Ideal lattices}

Let $\tau_K(t)$ be the number of integral ideals of $\cO_K$ of norm at most $t$.

\begin{lemma}\label{cm:lem:lattice}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tau_K(t)\le t(1+\log t)^{2g-1}$ for $t\ge1$, and
$\sum_{N\fc\le t}N\fc^{-\alpha}\le C_\alpha t^{1-\alpha}(1+\log t)^{2g-1}$ for
$0\le\alpha<1$.
\item Let $\fb$ be a fractional ideal of $K$ and $\ell=(N\fb)^{1/2g}$. Every nonzero
$y\in\fb$ has $|y|\ge\sqrt g\,\ell$. The lattice $\fb$ has a basis $b_1,\dots,b_{2g}$
with $c\,\ell\le|b_k|\le C\ell$; the dual basis $b_k^\sharp$ of $\fb^*$
\textup{(}$\ip{b_k^\sharp}{b_i}=\delta_{ki}$\textup{)} satisfies $|b_k^\sharp|\le C/\ell$;
and $\fb$ has a fundamental parallelepiped of diameter at most $C\ell$. Here $c,C$
depend on $K$ only.
\item Let $Y$ be balanced radii \eqref{nc:eq:balanced}, $\sy=x(Y)$, $\varrho=\sy^{1/2g}$, and let
$\fb,\ell$ be as in \textup{(b)} with $\ell\le\varrho$. For every $x_0\in\KR$ and
$0\le t\le\varrho$ the number of points of $x_0+\fb$ at distance at most $t$ from the
boundary of $\sB(Y)$ is at most $C\varrho^{2g-1}(t+\ell)/\covol(\fb)$, and
\[
   \#\bigl((x_0+\fb)\cap \sB(Y)\bigr)=\frac{\vol\sB(Y)}{\covol(\fb)}+
   O\Bigl(\frac{\varrho^{2g-1}\ell}{\covol(\fb)}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The number of integral ideals of norm $n$ is multiplicative in $n$, and for a prime
power $p^k$ it is the number of solutions of $\sum_if_ia_i=k$ in integers $a_i\ge0$,
where $f_i$ are the residue degrees of the at most $2g$ primes above $p$; the map
$(a_i)\mapsto(f_ia_i)$ is injective into the solutions of $\sum_{i\le2g}a'_i=k$, whose
number is $d_{2g}(p^k)$. So the number of ideals of norm $n$ is at most $d_{2g}(n)$, and
$\sum_{n\le t}d_m(n)\le t(1+\log t)^{m-1}$ by induction on $m$. The second bound follows
by a dyadic decomposition.
(b) We use the Euclidean norm $|w|^2=\sum_\sigma|w_\sigma|^2$ on $\KR$. For $0\ne y\in\fb$
one has $\prod_\sigma|\sigma y|^{n_\sigma}=|N_{K/\Q}y|\ge N\fb$, so by the inequality of
arithmetic and geometric means
$|y|^2=\sum_\sigma|y_\sigma|^2\ge\frac12\sum_\sigma n_\sigma|y_\sigma|^2\ge g\,(N\fb)^{1/g}$.
Take a basis as in (RB): $\prod_k|b_k|\le C\covol(\fb)=C'\ell^{2g}$, since
$\covol(\fb)=2^{-e-2s}\sqrt{|d_K|}\,N\fb$, and each $|b_k|\ge\sqrt g\,\ell$, so each
$|b_k|\le C''\ell$. Let $\iota$ be the linear isomorphism of $\KR$ that is the identity
on the real coordinates and $w_\sigma\mapsto2\conj{w_\sigma}$ on the complex ones; then
$\ip\theta z=(\iota\theta)\cdot z$ for the Euclidean scalar product. Hence
$b_k^\sharp=\iota^{-1}(b_k^\dagger)$, where $b_k^\dagger$ is the Euclidean dual basis, and
$|b_k^\sharp|\le|b_k^\dagger|$. The vector $b_k^\dagger$ is orthogonal to the $b_i$,
$i\ne k$, so its length is the reciprocal of the distance from $b_k$ to the span of the
others, which is the $(2g-1)$-dimensional volume of the parallelepiped of the others
divided by $\covol(\fb)$; hence $|b_k^\sharp|\le\prod_{i\ne k}|b_i|/\covol(\fb)\le C/\ell$.
The parallelepiped spanned by the $b_k$ has diameter at most $\sum|b_k|$.
(c) $\sB(Y)$ is a product of $e+2s$ discs and $2l$ intervals of radii
$Y_\sigma\asymp\varrho$. The set of points at distance at most $t'$ from its boundary is
contained in the union over $\sigma$ of the sets
$\{\,||y_\sigma|-Y_\sigma|\le t'\}\times\prod_{\sigma'\ne\sigma}\{|y_{\sigma'}|\le Y_{\sigma'}+t'\}$,
of total volume at most $C\varrho^{2g-1}t'$ for $t'\le C'\varrho$. Attach to each point of
$x_0+\fb$ its translate of the fundamental parallelepiped of (b); these cells are
disjoint, of volume $\covol(\fb)$ and diameter at most $C\ell$. The cells of the points
at distance at most $t$ from the boundary lie within $t+C\ell$ of it, which gives the
first statement; the second follows by comparing the union of the cells of the points in
$\sB(Y)$ with $\sB(Y)$.
\end{proof}

For an integral ideal $\fc$ and $\phi\in\KR$ let
\[
   T_\fc(\phi)=\sum_{y\in\fc\fa\cap \sB(Y)}e(\ip\phi y).
\]

\begin{lemma}[One lattice]\label{cm:lem:onelattice}
Let $Y$ be balanced radii, $\sy=x(Y)$, $\varrho=\sy^{1/2g}$, and let $\fc$ be an integral ideal with
$N\fc\,N\fa\le\sy$. Then for all $\phi\in\KR$
\[
   |T_\fc(\phi)|\ \le\ C\,\frac{\sy}{N\fc}\,
   \min\Bigl(1,\ \frac1{\varrho\cdot\dist(\phi,\fc^{-1}\fa^*)}\Bigr).
\]
\end{lemma}

\begin{proof}
Let $\fb=\fc\fa$, $\ell=(N\fb)^{1/2g}\le\varrho$, and $b_k$ the basis of
Lemma~\ref{cm:lem:lattice}(b). The trivial bound is $|T_\fc|\le\#(\fb\cap \sB(Y))\le
C\sy/N\fc$ by Lemma~\ref{cm:lem:lattice}(c). For each $k$, shifting the summation variable by $b_k\in\fb$,
\[
  T_\fc(\phi)\bigl(1-e(\ip\phi{b_k})\bigr)=\sum_{y\in\fb\cap \sB(Y)}e(\ip\phi y)
  -\sum_{y\in\fb\cap(\sB(Y)+b_k)}e(\ip\phi y),
\]
and the two sums differ only in points of $\fb$ at distance at most $|b_k|\le C\ell$
from the boundary of $\sB(Y)$. By Lemma~\ref{cm:lem:lattice}(c) and $|1-e(t)|\ge4\|t\|$, where
$\|t\|$ is the distance to the nearest integer,
\[
   |T_\fc(\phi)|\le\frac{C\varrho^{2g-1}\ell}{\covol(\fb)\,\|\ip\phi{b_k}\|}
   =\frac{C\sy}{\covol(\fb)}\cdot\frac{\ell}{\varrho\,\|\ip\phi{b_k}\|}\qquad(1\le k\le2g).
\]
Let $t_k\in[-\frac12,\frac12]$ with $t_k\equiv\ip\phi{b_k}$ modulo $1$. Then
$\phi-\sum_kt_kb_k^\sharp$ pairs integrally with every $b_i$, so it lies in $\fb^*$, and
$\dist(\phi,\fb^*)\le\sum_k|t_k||b_k^\sharp|\le(C/\ell)\max_k\|\ip\phi{b_k}\|$. Choosing
the best $k$ gives the lemma, since $\fb^*=\fc^{-1}\fa^*$.
\end{proof}

\begin{lemma}[Dichotomy for type I sums]\label{cm:lem:dich}
Let $Y$ be balanced radii, $\sy=x(Y)$, $\varrho=\sy^{1/2g}$, $\Delta=\sy^{1/10}$, $H=(\log\sy)^{4g+1}$. There
is $Y_1=Y_1(K,\fa)$ such that for $\sy\ge Y_1$ and every $\phi\in\KR$ one of the
following holds.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item $\displaystyle\sum_{N\fc\le\Delta}|T_\fc(\phi)|\le C\,\sy\,(\log\sy)^{-2g-1}$.
\item There is $t\in K$ with $N\ff_\fa(t)\le H^2$ and $|\phi-t|\le H/\varrho$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $A=2^i\le\Delta$ let $\cC_A$ be the set of integral ideals with $A\le N\fc<2A$ and
$\cB_A=\{\fc\in\cC_A:\dist(\phi,\fc^{-1}\fa^*)\le H/\varrho\}$. By
Lemma~\ref{cm:lem:onelattice} and Lemma~\ref{cm:lem:lattice}(a),
\[
  \sum_{\fc\in\cC_A}|T_\fc(\phi)|\le\frac{C\sy}{A}\Bigl(|\cB_A|+\frac{|\cC_A|}{H}\Bigr)
  \le\frac{C\sy}{A}\Bigl(|\cB_A|+\frac{2A(\log\sy)^{2g-1}}{H}\Bigr).
\]
If $|\cB_A|\le A/H$ for every $A$, summing over the at most $\log\sy$ values of $A$ gives
(I). Otherwise fix $A$ with $|\cB_A|>A/H$ and for each $\fc\in\cB_A$ a point
$t_\fc\in\fc^{-1}\fa^*$ with $|\phi-t_\fc|\le H/\varrho$. For $\fc,\fc'\in\cB_A$,
$t_\fc-t_{\fc'}$ lies in the fractional ideal $(\fc\fc')^{-1}\fa^*$, whose
nonzero elements have length at least $c\,(N\fc\,N\fc')^{-1/2g}\ge c\,(2\Delta)^{-1/g}$
by Lemma~\ref{cm:lem:lattice}(b). But $|t_\fc-t_{\fc'}|\le2H/\varrho=2H\sy^{-1/2g}$, which
is smaller than $c(2\Delta)^{-1/g}=c'\sy^{-1/(10g)}$ for $\sy\ge Y_1$. Hence all $t_\fc$
are equal to one point $t\in K$, and $t\in\fc^{-1}\fa^*$, that is,
$\ff:=\ff_\fa(t)$ divides $\fc$, for every $\fc\in\cB_A$. The number of
$\fc\in\cC_A$ divisible by $\ff$ is at most
$\tau_K(2A/N\ff)\le(2A/N\ff)(\log\sy)^{2g-1}$, and it is $0$ if $N\ff>2A$. So
$A/H<(2A/N\ff)(\log\sy)^{2g-1}$, which gives $N\ff<2H(\log\sy)^{2g-1}\le H^2$.
\end{proof}

\subsection{Lemma R}

\begin{lemma}[Lemma R]\label{nc:lem:R}
For every $\eps_1\in(0,1)$ there are $Q_1,\sK_1\ge1$, $\gamma_1\in(0,1)$ with
$\gamma_1\ge c_g/\log(2/\eps_1)$, and $Y_0$, depending on $K$, $\fa$ and $\eps_1$ only,
such that for all radii $Y$ with $\sy=x(Y)\ge Y_0$, all $2\le z\le\sy^{2\gamma_1}$, all sets
$\cQ$ of split primes of $F$ of norm at most $z$, all integral ideals $\fe$ of $\cO_K$
with $N\fe\le\log\sy$ that are prime to every prime of $K$ above $\cQ$, and all
$\phi\in\KR$:
\begin{align}
  \sum_{y\in\fe\fa\cap\sB(Y)}\rho_\cQ(y)&\le(1+\eps_1)\,V_\cQ\,
  \frac{\vol\sB(Y)}{N\fe\,\covol(\fa)},\label{nc:eq:R1}\\
  \Bigl|\sum_{y\in\fa\cap\sB(Y)}\rho_\cQ(y)\,e(\ip\phi y)\Bigr|&\le\eps_1\,V_\cQ\,
  \frac{\vol\sB(Y)}{\covol(\fa)}\qquad\text{if}\ \phi\notin\fM_\fa(Q_1,\sK_1;Y).\label{nc:eq:R2}
\end{align}
\end{lemma}

\begin{proof}
Both statements are equivariant under $\cO_K^\times$: for a unit $\epsilon$,
$y\mapsto\epsilon y$ maps $\fe\fa\cap\sB(Y)$ onto $\fe\fa\cap\sB(\epsilon Y)$,
$\rho_\cQ(\epsilon y)=\rho_\cQ(y)$, $\ip\phi{\epsilon y}=\ip{\phi\epsilon}y$,
$\vol\sB(\epsilon Y)=\vol\sB(Y)$, and \eqref{nc:eq:equiv} holds. So we may assume that $Y$ is
balanced \eqref{nc:eq:balanced}: $c_K^{-1}\varrho\le Y_\sigma\le c_K\varrho$ with
$\varrho=\sy^{1/2g}$. Choose an even $b$ with
$\epsilon_b\le\eps_1/4$ and $b\le C_g\log(2/\eps_1)$, and let $\gamma_1=\gamma_b$
(see \eqref{cm:eq:Lambdab}). Let $a^+_\fc,a^{\cE}_\fc$ be the coefficients of
Lemma~\ref{cm:lem:splitsieve} for $\cQ$, $z$, $b$. Since $z\le\sy^{2\gamma_b}$,
\[
   N\fc\le D_b^2=w_0^{2gw_0}z^{4b+12}\le w_0^{2gw_0}\sy^{2/25}\le\Delta:=\sy^{1/10}
\]
for $\sy\ge Y_0$, whenever a coefficient is not zero. The number of such $\fc$ is at
most $\tau_K(\Delta)\le\sy^{1/9}$. All error terms below are of the form
$O(\sy^{1-1/(4g)})$, and for each of the finitely many constants $C$ that occur, by \eqref{cm:eq:Vlower} and
$N\fe\le\log\sy$,
\begin{equation}\label{cm:eq:absorb}
   C\,\sy^{1-1/(4g)}\le\frac{\eps_1}{32}\cdot V_\cQ\,\frac{\vol\sB(Y)}{N\fe\,\covol(\fa)}
   \qquad(\sy\ge Y_0).
\end{equation}

\emph{Proof of \eqref{nc:eq:R1}.} By Lemma~\ref{cm:lem:splitsieve}(ii),
$\rho_\cQ(y)\le\vartheta^+(y)=\sum_{\fc:y\in\fc\fa}a^+_\fc$ for $y\ne0$. The ideals $\fc$
are prime to $\fe$, so $\fe\fa\cap\fc\fa=\fe\fc\fa$, an ideal lattice with
$\ell=(N\fe N\fc N\fa)^{1/2g}\le\varrho$. By Lemma~\ref{cm:lem:lattice}(c) and (a),
\begin{align*}
  \sum_{0\ne y\in\fe\fa\cap \sB(Y)}\vartheta^+(y)&=\sum_\fc a^+_\fc\,\#(\fe\fc\fa\cap \sB(Y)\setminus0)\\
  &=\frac{\vol\sB(Y)}{N\fe\covol(\fa)}\sum_\fc\frac{a^+_\fc}{N\fc}
  +O\Bigl(\varrho^{2g-1}\sum_{N\fc\le\Delta}N\fc^{-1+\frac1{2g}}+\sy^{1/9}\Bigr),
\end{align*}
and the error is $O(\sy^{1-\frac1{2g}+\frac1{20g}}(\log\sy)^{2g-1})=O(\sy^{1-1/(4g)})$. By
Lemma~\ref{cm:lem:splitsieve}(iii) the main term is at most
$(1+\eps_1/4)V_\cQ\vol\sB(Y)/(N\fe\covol(\fa))$; with \eqref{cm:eq:absorb} this proves
\eqref{nc:eq:R1}.

\emph{Proof of \eqref{nc:eq:R2}: reduction to type I sums.} By
Lemma~\ref{cm:lem:splitsieve}(ii),
\[
  \Bigl|\sum_{y\in\fa\cap \sB(Y)}\rho_\cQ(y)e(\ip\phi y)-\sum_\fc a^+_\fc T_\fc(\phi)\Bigr|
  \le\sum_{0\ne y\in\fa\cap \sB(Y)}\cE(y)+\sy^{1/9},
\]
(the term $\sy^{1/9}$ accounts for $y=0$), and as in the proof of \eqref{nc:eq:R1}
\begin{equation}\label{cm:eq:Esum}
  \sum_{0\ne y\in\fa\cap \sB(Y)}\cE(y)=\frac{\vol\sB(Y)}{\covol(\fa)}\sum_\fc\frac{a^{\cE}_\fc}{N\fc}
  +O(\sy^{1-1/(4g)})\le\frac{\eps_1}4V_\cQ\frac{\vol\sB(Y)}{\covol(\fa)}+O(\sy^{1-1/(4g)}).
\end{equation}
Apply Lemma~\ref{cm:lem:dich}. In case (I),
$|\sum_\fc a^+_\fc T_\fc(\phi)|\le C\sy(\log\sy)^{-2g-1}\le\frac{\eps_1}8V_\cQ\vol\sB(Y)/\covol(\fa)$
for $\sy\ge Y_0$, by \eqref{cm:eq:Vlower}, and \eqref{nc:eq:R2} follows for every $\phi$.

\emph{Case \textup{(II)}: small denominators.} Now $\phi=t+\eta$ with $t\in K$,
$\ff:=\ff_\fa(t)$, $M:=N\ff\le H^2$ and $|\eta|\le H/\varrho$, where
$H=(\log\sy)^{4g+1}$. The integer $M$ lies in $\ff$, so $Mt\in\fa^*$ and
$\psi(y):=e(\ip ty)$ is a character of $\fa/M\fa$. Let $\cQ'$ be the set of
$\fp\in\cQ$ not dividing $M\cO_F$, and $\fQ$ the product of the prime ideals of $K$
above the primes of $\cQ\setminus\cQ'$; it is a squarefree ideal all of whose prime
factors divide $M$, so $M\fa\subseteq\fP\fa$ for each $\fP\mid\fQ$. Let
$\cR\subseteq\fa/M\fa$ be the set of classes not contained in any $\fP\fa$,
$\fP\mid\fQ$. Then
\begin{gather*}
  \rho_\cQ(y)=1_\cR(y\bmod M\fa)\,\rho_{\cQ'}(y),\\
  \frac{|\cR|}{M^{2g}}=\prod_{\fP\mid\fQ}\Bigl(1-\frac1{N\fP}\Bigr)
  =\prod_{\fp\in\cQ\setminus\cQ'}\Bigl(1-\frac1{N\fp}\Bigr)^2,\qquad
  V_\cQ=V_{\cQ'}\frac{|\cR|}{M^{2g}},
\end{gather*}
by the Chinese remainder theorem for $\fa/\fQ\fa$. Therefore
\begin{equation}\label{cm:eq:classes}
  \sum_{y\in\fa\cap \sB(Y)}\rho_\cQ(y)e(\ip\phi y)=\sum_{\varsigma\in\cR}\psi(\varsigma)
  \sum_{\substack{y\in \sB(Y)\\ y\equiv\varsigma\ (M\fa)}}\rho_{\cQ'}(y)\,e(\ip\eta y).
\end{equation}
Apply Lemma~\ref{cm:lem:splitsieve} to $\cQ'$ (same $z$, $b$), with coefficients again
denoted $a^+_\fc,a^{\cE}_\fc$. Every $\fc$ that occurs is prime to $M$, so
$(\varsigma+M\fa)\cap\fc\fa$ is a coset of the ideal lattice $M\fc\fa$, of covolume
$v_\fc=M^{2g}N\fc\covol(\fa)$ and with $\ell\le CM\Delta^{1/2g}\le\varrho$. For a coset
$\Lambda'$ of such a lattice we compare the sum with an integral cell by cell, using the
fundamental parallelepipeds of Lemma~\ref{cm:lem:lattice}(b), (c): for $u$ in the cell of
$y$, $|e(\ip\eta y)-e(\ip\eta u)|\le2\pi|\ip\eta{y-u}|\le C|\eta|\ell$; the number of
cells meeting $\sB(Y)$ is at most $C\sy/v_\fc$, and the cells meeting the boundary have
total volume at most $C\varrho^{2g-1}\ell$. Hence
\begin{equation}\label{cm:eq:cellint}
  \Bigl|\sum_{y\in\Lambda'\cap \sB(Y)}e(\ip\eta y)-\frac{J(\eta,Y)}{v_\fc}\Bigr|
  \le\frac{C\,\sy\,\ell}{v_\fc}\Bigl(\frac1\varrho+|\eta|\Bigr),\qquad
  J(\eta,Y)=\int_{\sB(Y)}e(\ip\eta u)\,du .
\end{equation}
The integral factorises over the places $\sigma$ of $K$. At a complex place, with
$\int_{|u|\le Y_\sigma}e(2\re(\eta_\sigma u))\,d^2u=Y_\sigma J_1(4\pi|\eta_\sigma|Y_\sigma)/(2|\eta_\sigma|)$
and the bounds $|J_1(x)|\le x/2$ and $|J_1(x)|\le x^{-1/2}$ for the Bessel function, the
factor has absolute value at most $\pi Y_\sigma^2\min(1,(|\eta_\sigma|Y_\sigma)^{-3/2})$. At a
real place the factor is
\[
  \int_{-Y_\sigma}^{Y_\sigma}e(\eta_\sigma u)\,du=\frac{\sin(2\pi\eta_\sigma Y_\sigma)}{\pi\eta_\sigma},
  \qquad\text{of absolute value at most}\quad2Y_\sigma\min\bigl(1,(|\eta_\sigma|Y_\sigma)^{-1}\bigr).
\]
Hence
\begin{equation}\label{nc:eq:J}
  |J(\eta,Y)|\le\vol\sB(Y)\,\min_\sigma\min\bigl(1,\ (|\eta_\sigma|Y_\sigma)^{-1}\bigr).
\end{equation}
\emph{The archimedean main term is a product over the places, so it is small as soon
as one coordinate of $\eta$ is far from $0$ on the scale $Y_\sigma^{-1}$.} This is the
reason for the coordinatewise definition \eqref{nc:eq:major} of the major arcs.

Insert $\rho_{\cQ'}=\vartheta^+-(\vartheta^+-\rho_{\cQ'})$ in \eqref{cm:eq:classes}. The
contribution of $\vartheta^+$ is, by \eqref{cm:eq:cellint} and
Lemma~\ref{cm:lem:splitsieve}(iii) (which gives $\sum_\fc a^+_\fc/N\fc=(1+\vartheta_0\epsilon_b)V_{\cQ'}$
with $0\le\vartheta_0\le1$),
\[
  \sum_{\varsigma\in\cR}\psi(\varsigma)\sum_\fc a^+_\fc\frac{J(\eta,Y)}{M^{2g}N\fc\covol(\fa)}+\mathrm{Err}
  =(1+\vartheta_0\epsilon_b)\,V_\cQ\,\frac{J(\eta,Y)}{\covol(\fa)}\cdot\frac{c_\cR(\psi)}{|\cR|}
  +\mathrm{Err},\qquad c_\cR(\psi)=\sum_{\varsigma\in\cR}\psi(\varsigma),
\]
with
$|\mathrm{Err}|\le M^{2g}\sum_{N\fc\le\Delta}C\sy(M^{2g}N\fc)^{-1+\frac1{2g}}(1+H)\varrho^{-1}+\sy^{1/9}M^{2g}
\le CMH\,\sy^{1-\frac1{2g}+\frac1{20g}}(\log\sy)^{2g-1}+\sy^{1/9}M^{2g}$, which is
$O(\sy^{1-1/(4g)})$ because $M\le H^2$ is a power of $\log\sy$. The contribution of
$\vartheta^+-\rho_{\cQ'}$ is at most
\[
  \sum_{\varsigma\in\cR}\ \sum_{\substack{0\ne y\in \sB(Y)\\ y\equiv\varsigma\ (M\fa)}}\cE(y)
  =|\cR|\,\frac{\vol\sB(Y)}{M^{2g}\covol(\fa)}\sum_\fc\frac{a^{\cE}_\fc}{N\fc}+O(\sy^{1-1/(4g)})
  \le\epsilon_b\,V_\cQ\,\frac{\vol\sB(Y)}{\covol(\fa)}+O(\sy^{1-1/(4g)}),
\]
by Lemma~\ref{cm:lem:lattice}(c) for the cosets of $M\fc\fa$ and
Lemma~\ref{cm:lem:splitsieve}(iii) for $\cQ'$.

\emph{The Ramanujan-type sum.} By inclusion and exclusion over the ideals $\fd\mid\fQ$,
$1_\cR=\sum_{\fd\mid\fQ}\mu(\fd)1_{\fd\fa/M\fa}$, and $\psi$ is trivial on $\fd\fa$ if
and only if $\ff\mid\fd$ (Section~\ref{nc:sec:not}). So
$c_\cR(\psi)=M^{2g}\sum_{\fd\mid\fQ,\ \ff\mid\fd}\mu(\fd)/N\fd$. This vanishes unless
$\ff\mid\fQ$, and then, writing $\fd=\ff\fd'$,
\[
  \frac{|c_\cR(\psi)|}{|\cR|}=\frac1{N\ff}\prod_{\fP\mid\ff}\Bigl(1-\frac1{N\fP}\Bigr)^{-1}
  =\prod_{\fP\mid\ff}\frac1{N\fP-1}\ \le\ 2^g\,N\ff^{-1/2},
\]
because $N\fP-1\ge\sqrt{N\fP}$ if $N\fP\ge3$, and at most $2g$ primes of $K$ have norm
$2$, each contributing the factor $1=\sqrt2\cdot2^{-1/2}$.

\emph{Conclusion.} Let $\phi\notin\fM_\fa(Q_1,\sK_1;Y)$. In case (II) the pair
$(t,\eta)$ has $N\ff_\fa(t)>Q_1$, or $|\eta_\sigma|Y_\sigma>\sK_1$ for some $\sigma$. In the
first case $|c_\cR(\psi)|/|\cR|\le2^gQ_1^{-1/2}$, in the second
$|J(\eta,Y)|\le\vol\sB(Y)\,\sK_1^{-1}$ by \eqref{nc:eq:J}. Altogether
\[
  \Bigl|\sum_{y\in\fa\cap \sB(Y)}\rho_\cQ(y)e(\ip\phi y)\Bigr|\le V_\cQ\frac{\vol\sB(Y)}{\covol(\fa)}
  \Bigl(2\bigl(2^gQ_1^{-1/2}+\sK_1^{-1}\bigr)+\epsilon_b\Bigr)+O(\sy^{1-1/(4g)}).
\]
Choose $Q_1,\sK_1$ with $2(2^gQ_1^{-1/2}+\sK_1^{-1})\le\eps_1/4$ and use
\eqref{cm:eq:absorb}.
\end{proof}

\begin{remark}[Primes of norm $2$]
If a split prime has norm $2$ (for instance $2$ in $\Q(\sqrt{-7})$), then
$g(\fp)=\frac34$, which Lemma~\ref{cm:lem:splitsieve} allows, and the factor
$(N\fP-1)^{-1}$ equals $1$: frequencies with denominator $\fP$ are genuinely major for
the sifted sums. They belong to $\fM_\fa(Q_1,\cdot)$ as soon as $Q_1\ge4^g$, and the
bound $2^gN\ff^{-1/2}$ takes care of large denominators.
\end{remark}

\subsection{Counting norms by reduced representatives}

For a CM field a norm $\nu$ can be counted as $\sum_{y\in\Phi_\nu}1/r(\nu)$, a sum over the
whole fibre. In general the fibre is infinite; the following lemma replaces that
identity by an inequality, and it gives the upper bound for the number of norms that
the proof needs, without any asymptotic count of norms.

Let $c_1=9e^{2C_\Lambda}$. For radii $R$ let $R'=R'(R)$ be the radii
\[
   R'_\sigma=\sqrt{c_1}\,e^{C_\Lambda}\sqrt{X_\rho(R)}\qquad(\sigma\mid\rho),
\]
so that $x(R')=C_5\,x(R)$ with $C_5=(c_1e^{2C_\Lambda})^g$. For $z\ge2$ and
$y\in\fa\setminus\{0\}$ let $\mathsf p^z(y)$ be the number of split primes of norm at most
$z$ dividing $\fm_{N(y)}$.

\begin{lemma}[Counting lemma]\label{nc:lem:count}
For every set $\cE\subseteq\cN_\fa$, all radii $R$ and every $z\ge2$,
\[
  \#\{\nu\in\cE:\ t_R(\nu)\in\fT_{c_1}\}\ \le\sum_{0\ne y\in\fa\cap\sB(R')}
  \frac{1_\cE(N(y))}{r_*(N(y))}\ \le\ 2^{|\cG|^2}\sum_{0\ne y\in\fa\cap\sB(R')}
  1_\cE(N(y))\,2^{-\mathsf p^z(y)} .
\]
There are $C_4$ and $x_1$, depending on $K$ and $\fa$ only, such that for all radii $R$
with $x=x(R)\ge x_1$
\begin{equation}\label{nc:eq:C4}
   \#\{\nu\in\cN_\fa:\ t_R(\nu)\in\fT_{c_1}\}\ \le\ C_4\,\frac{x}{\sqrt{\log x}} .
\end{equation}
\end{lemma}

\begin{proof}
Let $\nu\in\cN_\fa$ with $t_R(\nu)\in\fT_{c_1}$, that is, $|\rho(\nu)|\le c_1X_\rho$ for
all $\rho$. Every orbit of $U^1$ in $\Phi_\nu$ contains a reduced element $y$
(Section~\ref{nc:sub:pos}), and by \eqref{nc:eq:reducedsize}
$|\sigma y|\le e^{C_\Lambda}\sqrt{|\rho(\nu)|}\le R'_\sigma$ for $\sigma\mid\rho$ (at
Euclidean places $|\sigma y|=\sqrt{\rho(\nu)}$). So $\Phi_\nu\cap\sB(R')$ has at least
$r_*(\nu)$ elements, which is the first inequality. The second is
Lemma~\ref{nc:lem:fibre}(c), since $\mathsf p^z(y)\le\mathsf p_{\rm s}(\fm_{N(y)})$.

For \eqref{nc:eq:C4}: $2^{-\mathsf p^z(y)}=\ncE\,\rho_{\bQ}(y)$ ($\ncE$ denotes expectation) for the random set $\bQ$ that
contains each split prime of norm at most $z$ independently with probability $\frac12$,
and $\ncE V_{\bQ}=\prod(1-\frac1{N\fp}+\frac1{2N\fp^2})\le C_0/\sqrt{\log z}$, the product
over these primes, by \eqref{nc:eq:Ppr}. Let $\gamma_1,Y_0$ be given by
Lemma~\ref{nc:lem:R} for $\eps_1=\frac12$, $x\ge x_1:=\max(Y_0,2^{1/\gamma_1})$ and $z=x^{\gamma_1}$, so that $z\ge2$ as
Lemma~\ref{nc:lem:R} requires; then
$z\le x(R')^{2\gamma_1}$. By \eqref{nc:eq:R1} with $\fe=(1)$ for each realisation of $\bQ$,
the right side of the first display for $\cE=\cN_\fa$ is at most
$2^{|\cG|^2}\cdot\frac32\cdot C_0(\gamma_1\log x)^{-1/2}\vol(\sB_1)C_5\,x/\covol(\fa)$.
\end{proof}

\begin{lemma}[Exceptional norms]\label{nc:lem:X}
There is $C_2=C_2(K,\fa)$ with the following property. Let $\eps_1\in(0,1)$ and let
$\gamma_1,Y_0$ be as in Lemma~\ref{nc:lem:R}. For every window $\cW$ and all radii $R$ with
$x=x(R)\ge\max(Y_0,P_2^{1/\gamma_1},\exp(P_2^2))$,
\[
  \#\{\nu\in\cN_\fa:\ t_R(\nu)\in\fT_{c_1},\ \nu_1\notin\cG_\cW\}\ \le\
  \frac{C_2}{\sqrt{\gamma_1}}\Bigl(e^{-\vk/4}+\frac1{P_1}\Bigr)\frac{x}{\sqrt{\log x}} .
\]
\end{lemma}

\begin{proof}
Let $z=x^{\gamma_1}\ge P_2$ and let $\mathsf p_\cW(y)$ be the number of primes of $\cW$
dividing $\fm_{N(y)}$. By Lemma~\ref{nc:lem:count} the left side is at most
$2^{|\cG|^2}\sum_{0\ne y\in\fa\cap\sB(R')}1_\cE(N(y))2^{-\mathsf p^z(y)}$ with
$\cE=\{\nu:\nu_1\notin\cG_\cW\}$. We have $\vol\sB(R')/\covol(\fa)=C\,x$, $x(R')\ge x$, and
$z\le x(R')^{2\gamma_1}$. If $\nu_1\notin\cG_\cW$ then (i) $\mathsf p_\cW<\vk/4$, or (ii)
$\mathsf p_\cW>4\vk$, or (iii) $\fp^2\mid\fm_\nu$ for some $\fp\in\cW$.

(i) $1\le2^{\vk/4}2^{-\mathsf p_\cW(y)}$, and $2^{-\mathsf p^z(y)}2^{-\mathsf p_\cW(y)}=\ncE\rho_{\bQ'}(y)$
for the random set $\bQ'$ that contains the primes of $\cW$ with probability $\frac34$
and the other split primes of norm at most $z$ with probability $\frac12$,
independently. By \eqref{cm:eq:gdef},
$\ncE V_{\bQ'}=\prod_\cW(1-\frac3{2N\fp}+\frac3{4N\fp^2})\prod_{\rm other}(1-\frac1{N\fp}+\frac1{2N\fp^2})$,
and $1-\frac3{2N}+\frac3{4N^2}\le(1-\frac1N+\frac1{2N^2})(1-\frac1{2N}+\frac1{N^2})$ for
$N\ge1$. With \eqref{nc:eq:Ppr} and $\sum_\cW N\fp^{-2}\le g$ we get
$\ncE V_{\bQ'}\le C(\log z)^{-1/2}e^{-\vk/2}$. By \eqref{nc:eq:R1} (with $\fe=(1)$, for each
realisation of $\bQ'$) the number of such $\nu$ is at most
$C2^{\vk/4}e^{-\vk/2}x/\sqrt{\log z}\le Ce^{-\vk/4}x/\sqrt{\gamma_1\log x}$.

(ii) $1\le2^{-4\vk}2^{\mathsf p_\cW(y)}$, and $2^{-\mathsf p^z}2^{\mathsf p_\cW}=\ncE\rho_{\bQ''}$ with
$\bQ''$ random among the split primes of norm at most $z$ outside $\cW$ (probability
$\frac12$). Since $(1-\frac1N+\frac1{2N^2})^{-1}\le\exp(\frac1N+\frac1{N^2})$ for $N\ge5$,
$\ncE V_{\bQ''}\le C(\log z)^{-1/2}e^{\vk}$, and the number of such $\nu$ is at most
$C2^{-4\vk}e^{\vk}x/\sqrt{\log z}\le Ce^{-\vk/4}x/\sqrt{\gamma_1\log x}$.

(iii) If $\fp^2\mid\fm_{N(y)}$ then $y\in\fe\fa$ for some
$\fe\in\{\fP^2,\fP\tP,\tP^2\}$, with $N\fe=N\fp^2\le P_2^2\le\log x\le\log x(R')$. Let
$\bQ'''$ be random among the split primes of norm at most $z$ other than $\fp$
(probability $\frac12$); $2^{-\mathsf p^z(y)}\le\ncE\rho_{\bQ'''}(y)$, $\fe$ is prime to
$\bQ'''$, and $\ncE V_{\bQ'''}\le2C_0(\log z)^{-1/2}$. By \eqref{nc:eq:R1} for $\fe\fa$ the number
of such $\nu$, for one $\fp$, is at most $C\,x\,N\fp^{-2}(\log z)^{-1/2}$, and
$\sum_{\fp\in\cW}N\fp^{-2}\le g\sum_{n\ge P_1}n^{-2}\le2g/P_1$.
\end{proof}

\section{Fibre sums on minor arcs}\label{nc:sec:E}

\subsection{Truncated fibre sums}\label{nc:sub:identity}

For radii $R$ and $\nu\in\cN_\fa$ the \emph{truncated fibre sum} is
\[
   S_\nu(\theta)=S^R_\nu(\theta)=\sum_{d\in\Phi_\nu\cap\sB(3R)}e(\ip\theta d)\qquad(\theta\in\KR),
\]
a finite sum, invariant under translation of $\theta$ by $\fa^*$.

\begin{lemma}\label{nc:lem:identity}
Let $R$ be radii and $\nu\in\cN_\fa$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $t_R(\nu)\in\fT_9^{\eta_0}$ then
$|S^R_\nu(\theta)|\le\#(\Phi_\nu\cap\sB(3R))\le L_3(\eta_0)\,r_*(\nu)$ for all $\theta$.
\item For $\epsilon\in\cO_K^\times$: $S^{\epsilon R}_{N(\epsilon)\nu}(\theta)=S^R_\nu(\theta\epsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \eqref{nc:eq:Lc} with $c=3$. (b) $d\mapsto\epsilon d$ maps $\Phi_\nu\cap\sB(3R)$ onto
$\Phi_{N(\epsilon)\nu}\cap\sB(3\epsilon R)$, and $\ip\theta{\epsilon d}=\ip{\theta\epsilon}d$.
\end{proof}

So fibres are normalised by the number $r_*(\nu)$ of orbits, which is multiplicative in
the sense of Lemma~\ref{nc:lem:reduced}. The price is the factor
$\#(\Phi_\nu\cap\sB(3R))/r_*(\nu)$, which is of the order of
$\prod_\rho(1+\log(9/|t_\rho|))$ and unbounded; it is bounded for types in
$\fT_9^{\eta_0}$, and the types outside $\fT_9^{\eta_0}$ fill a set of measure
$O(\eta_0)$. In the application in \cite{amit-ar} the sum $S^R_\nu$ arises from a set
$S\subseteq\sB(R)$ through $\#\{(z,z')\in S^2:N(z-z')=\nu\}=\int|\widehat{1_S}|^2S^R_\nu$;
the truncation at $3R$ instead of $2R$ leaves room for a smoothing of $1_S$ by a measure
supported in $\sB(R/2)$.

\subsection{The theorem}

\begin{theorem}[Theorem E]\label{nc:thm:E}
For every $\eps>0$ and $\eta_0\in(0,1)$ there are $Q,\sK\ge1$ and $x_0$, depending on
$K$, $\fa$, $\eps$, $\eta_0$ only, such that for all radii $R$ with $x=x(R)\ge x_0$ and all
$\theta\in\KR\setminus\fM_\fa(Q,\sK;R)$
\[
  \sum_{\nu\in\cN_\fa,\ t_R(\nu)\in\fT_9^{\eta_0}}\frac{|S^R_\nu(\theta)|}{r_*(\nu)}\ \le\
  \eps\,\frac{x}{\sqrt{\log x}} .
\]
\end{theorem}

The proof has the plan of Section~\ref{sec:gauss} (window factorisation,
Cauchy--Schwarz, sieve majorant, Lemma~R), with three new steps: the orbit count in
the first factor, the counting lemma in place of an asymptotic count of norms, and
the form of the boxes after the square is expanded.
No assumption on the shape of $R$ is needed. Let
\[
  L'=L'(\eta_0)=w_K\,C'_\Lambda\bigl(1+\log(c_1/\eta_0)\bigr)^k,\qquad c_1=9e^{2C_\Lambda},
\]
with $C'_\Lambda$ as in Lemma~\ref{nc:lem:orbit}; $L'$ and $L_3(\eta_0)$ depend on $K$ and
$\eta_0$ only. We fix a window $\cW$ (chosen in Step~5), with the notation of
Section~\ref{nc:sec:alg}: the set $\cG_\cW$, the reduced representatives $\cX_m$, and the
constants \eqref{nc:eq:windowconst}.

\begin{proof}
\emph{Step 1: factorisation and Cauchy--Schwarz.} Let $\nu\in\cN_\fa$ with
$t_R(\nu)\in\fT_9^{\eta_0}$ and $m:=\nu_1\in\cG_\cW$, $m=\prod_{\fp\in T}\pi_\fp$, and let
$\nu_2=\nu/m$. By \eqref{nc:eq:21},
\[
  S_\nu(\theta)=\sum_{y\in\Phi_{\nu_2}}\ \sum_{x\in\cX_m}1[xy\in\sB(3R)]\,e(\ip{\theta x}y)
  =2^{|T|}\sum_{y\in\Phi_{\nu_2}}G_m(\theta;y),
\]
where for $y\in\fa$
\[
  G_m(\theta;y):=2^{-|T|}\sum_{x\in\cX_m}1[xy\in\sB(3R)]\,e(\ip{\theta x}y),\qquad|G_m|\le1 .
\]
Let $Y^m$ be the radii $Y^m_\sigma=3e^{C_\Lambda}R_\sigma/\sqrt{|\rho(m)|}$ ($\sigma\mid\rho$).
Suppose $y\in\Phi_{\nu_2}$ and $G_m(\theta;y)\ne0$. Then $|\sigma x||\sigma y|\le3R_\sigma$
for some $x\in\cX_m$ and all $\sigma$, so $y\in\sB(Y^m)$ by \eqref{nc:eq:22}; and at the
places $\rho$ that are not Euclidean,
$|\rho(N(y))|=|\rho(\nu)|/|\rho(m)|\ge\eta_0X_\rho/|\rho(m)|$. Let $\mathsf P_m$ be the set
of $y\in\fa\cap\sB(Y^m)$, $y\ne0$, with $|\rho(N(y))|\ge\eta_0X_\rho/|\rho(m)|$ at every
place $\rho$ that is not Euclidean. For such $y$,
$|\bN(y/Y^m)_\rho|=|\rho(N(y))|\,|\rho(m)|/(9e^{2C_\Lambda}X_\rho)\ge\eta_0/c_1$, and all
elements of the orbit $yU^1$ have the same norm. By Lemma~\ref{nc:lem:orbit} (with
$Y=Y^m$):
\begin{equation}\label{nc:eq:Lprime}
  \#\bigl(yU^1\cap\mathsf P_m\bigr)=\#\bigl(yU^1\cap\sB(Y^m)\bigr)\le L'\qquad(y\in\mathsf P_m).
\end{equation}
Let $W_\cW(y)=1/r_*(N(y))$ if $y\in\fa\setminus\{0\}$ and $\fm_{N(y)}$ is prime to $\cW$,
and $W_\cW(y)=0$ otherwise. By \eqref{nc:eq:21}, $r_*(\nu)=2^{|T|}r_*(\nu_2)$, and by
Lemma~\ref{nc:lem:reduced}(a) the map $\nu\mapsto(m,\nu_2)$ is injective. Hence
\begin{align}
  \Sigma_1:=\sum_{\substack{t_R(\nu)\in\fT_9^{\eta_0}\\ \nu_1\in\cG_\cW}}
  \frac{|S_\nu(\theta)|}{r_*(\nu)}
  &\le\sum_{m\in\cG_\cW}\ \sum_{y\in\mathsf P_m}W_\cW(y)\,|G_m(\theta;y)|\notag\\
  &\le\Bigl(\sum_{m\in\cG_\cW}\sum_{y\in\mathsf P_m}W_\cW(y)\Bigr)^{1/2}
  \Bigl(\sum_{m\in\cG_\cW}\ \sum_{y\in\fa\cap\sB(Y^m)}W_\cW(y)\,|G_m(\theta;y)|^2\Bigr)^{1/2}.
  \label{nc:eq:CS}
\end{align}

\emph{Step 2: the first factor.} Fix $m\in\cG_\cW$. The $y\in\mathsf P_m$ with
$W_\cW(y)\ne0$ lie in the fibres $\Phi_{\nu_2}$ of those $\nu_2\in\cN_\fa$ for which
$\fm_{\nu_2}$ is prime to $\cW$ and $\Phi_{\nu_2}\cap\mathsf P_m\ne\emptyset$. Each such
fibre consists of $r_*(\nu_2)$ orbits, each with at most $L'$ points in $\mathsf P_m$ by
\eqref{nc:eq:Lprime}. So $\sum_{y\in\mathsf P_m}W_\cW(y)\le L'\cdot\#\{\nu_2\}$. For each
pair $(m,\nu_2)$ that occurs, $\nu=m\nu_2$ lies in $\cN_\fa$, different pairs give
different $\nu$ (Lemma~\ref{nc:lem:reduced}(a)), and
$|\rho(\nu)|=|\rho(m)|\,|\rho(N(y))|\le|\rho(m)|\,(Y^m_{\sigma_\rho})^2$, respectively
$|\rho(m)|\,Y^m_{\sigma_\rho}Y^m_{\sigma'_\rho}$, which is $c_1X_\rho$ in both cases; that
is, $t_R(\nu)\in\fT_{c_1}$. By \eqref{nc:eq:C4}, for $x\ge x_1$,
\begin{equation}\label{nc:eq:first}
  \sum_{m\in\cG_\cW}\sum_{y\in\mathsf P_m}W_\cW(y)\ \le\ L'\,C_4\,\frac{x}{\sqrt{\log x}} .
\end{equation}

\emph{Step 3: the second factor.} Let $z\ge P_2$ and let $\bQ$ be the random set of
split primes of norm at most $z$ that contains every prime of $\cW$, and every other
split prime of norm at most $z$ independently with probability $\frac12$. By
Lemma~\ref{nc:lem:fibre}(c), for $y\in\fa\setminus\{0\}$,
\begin{equation}\label{nc:eq:majorant}
  W_\cW(y)\le2^{|\cG|^2}\,1[\fm_{N(y)}\ \text{prime to}\ \cW]\;
  2^{-\#\{\fp\ \mathrm{split},\ N\fp\le z,\ \fp\notin\cW,\ \fp\mid\fm_{N(y)}\}}
  =2^{|\cG|^2}\,\ncE\,\rho_{\bQ}(y).
\end{equation}
Since $|N_{F/\Q}(\pi_\fp)|=N\fp$ we have
$\sum_{m\in\cG_\cW}|N_{F/\Q}(m)|^{-1}\le\prod_{\fp\in\cW}(1+1/N\fp)$; also
$\ncE V_{\bQ}=\prod_\cW(1-\frac1{N\fp})^2\prod(1-\frac1{N\fp}+\frac1{2N\fp^2})$, the second
product over the split primes of norm at most $z$ outside $\cW$, and
$(1+\frac1p)(1-\frac1p)^2\le1-\frac1p+\frac1{2p^2}$. With \eqref{nc:eq:Ppr},
\begin{equation}\label{nc:eq:EV}
  \Bigl(\sum_{m\in\cG_\cW}\frac1{|N_{F/\Q}(m)|}\Bigr)\ncE V_{\bQ}\le
  \prod_{\substack{\fp\ \mathrm{split}\\ N\fp\le z}}\Bigl(1-\frac1{N\fp}+\frac1{2N\fp^2}\Bigr)
  \le\frac{C_0}{\sqrt{\log z}},\qquad C_0=C_0(K)
\end{equation}
($C_0$ is the constant used in the proof of Lemma~\ref{nc:lem:count}).

Fix $m\in\cG_\cW$ and a realisation of $\bQ$, and expand the square:
\[
  \sum_{y\in\fa\cap\sB(Y^m)}\rho_{\bQ}(y)\,|G_m(\theta;y)|^2=4^{-|T|}\sum_{x,x'\in\cX_m}\
  \sum_{\substack{y\in\fa\cap\sB(Y^m)\\ xy\in\sB(3R),\ x'y\in\sB(3R)}}\rho_{\bQ}(y)\,
  e\bigl(\ip{\theta(x-x')}y\bigr).
\]
\emph{The box-intersection step.} The condition $xy\in\sB(3R)$ says
$|\sigma y|\le3R_\sigma/|\sigma x|$ for every $\sigma$: it puts $y$ in the centred box
$x^{-1}\sB(3R)=\sB\bigl((3R_\sigma/|\sigma x|)_\sigma\bigr)$. The intersection of two
centred boxes is a centred box. So the two conditions together say $y\in\sB(Y^{x,x'})$
with
\[
   Y^{x,x'}_\sigma=\min\Bigl(\frac{3R_\sigma}{|\sigma x|},\ \frac{3R_\sigma}{|\sigma x'|}\Bigr),
\]
and by \eqref{nc:eq:22} $Y^{x,x'}_\sigma\le Y^m_\sigma$, so the condition $y\in\sB(Y^m)$ is
implied. The inner sum is therefore $\sum_{y\in\fa\cap\sB(Y^{x,x'})}\rho_{\bQ}(y)\,
e(\ip{\theta(x-x')}y)$, a sum of the kind treated in Lemma~\ref{nc:lem:R}. This is the place
where the sharp cut-off by the box is used; a smooth cut-off in the direction of $U^1$
would not lead to sums covered by Lemma~\ref{nc:lem:R}. By \eqref{nc:eq:22} and
$\prod_\sigma|\sigma x|^{n_\sigma}=|N_{K/\Q}(x)|=|N_{F/\Q}(m)|=
\prod_\sigma\sqrt{|\rho(m)|}^{\,n_\sigma}$,
\begin{equation}\label{nc:eq:Ybounds}
  \frac{9^g\,e^{-2gC_\Lambda}\,x}{|N_{F/\Q}(m)|}\ \le\ x(Y^{x,x'})\ \le\
  \frac{9^g\,x}{|N_{F/\Q}(m)|},\qquad
  Y^{x,x'}_\sigma\ \ge\ \frac{3e^{-C_\Lambda}R_\sigma}{\sqrt{m_+}} .
\end{equation}
Let $\eps_1\in(0,1)$ and let $Q_1,\sK_1,\gamma_1,Y_0$ be given by Lemma~\ref{nc:lem:R}. Put
\begin{equation}\label{nc:eq:QK}
  Q=N_+Q_1,\qquad\sK=\sK_1\,e^{C_\Lambda}\sqrt{m_+}/b_-,\qquad z=x^{\gamma_1},
\end{equation}
and assume $x\ge\max\bigl(N_0e^{2gC_\Lambda}Y_0,\ (N_0e^{2gC_\Lambda})^2,\ P_2^{1/\gamma_1}\bigr)$.
Then by \eqref{nc:eq:Ybounds} $x(Y^{x,x'})\ge Y_0$ and $P_2\le z\le x(Y^{x,x'})^{2\gamma_1}$, so
Lemma~\ref{nc:lem:R} applies to every box $\sB(Y^{x,x'})$, with $\fe=(1)$ and $\cQ=\bQ$.

\emph{Diagonal terms}, $x=x'$: since $\vol\sB(Y)=\vol(\sB_1)x(Y)$ and
$\vol(\sB_3)=9^g\vol(\sB_1)$, by \eqref{nc:eq:R1} and \eqref{nc:eq:Ybounds} each is at most
\[
   (1+\eps_1)\,V_{\bQ}\,\frac{\vol(\sB_3)\,x}{|N_{F/\Q}(m)|\,\covol(\fa)} .
\]

\emph{Off-diagonal terms}, $b=x-x'\in\cB_\cW$. Let $\theta\notin\fM_\fa(Q,\sK;R)$. We
claim that $\theta b\notin\fM_\fa(Q_1,\sK_1;Y^{x,x'})$. Otherwise $\theta b=t+\eta$ with
$t\in K$, $N\ff_\fa(t)\le Q_1$ and
$|\eta_\sigma|\le\sK_1/Y^{x,x'}_\sigma\le\sK_1e^{C_\Lambda}\sqrt{m_+}/(3R_\sigma)$ for all
$\sigma$, by \eqref{nc:eq:Ybounds}. Then $\theta=t/b+\eta/b$ (the element $b\in\cO_K$ is not
$0$, so it is invertible in $\KR$). The ideal $\ff_\fa(t)\,(b)$ is contained in
$\ff_\fa(t/b)$, so $N\ff_\fa(t/b)\le Q_1|N_{K/\Q}(b)|\le Q_1N_+=Q$; and
$|\eta_\sigma/\sigma(b)|\le\sK_1e^{C_\Lambda}\sqrt{m_+}/(3b_-R_\sigma)\le\sK/R_\sigma$. So
$\theta\in\fM_\fa(Q,\sK;R)$, a contradiction. Hence \eqref{nc:eq:R2} applies:
each off-diagonal inner sum is at most
$\eps_1V_{\bQ}\vol(\sB_3)\,x/(|N_{F/\Q}(m)|\covol(\fa))$ in absolute value.

There are $2^{|T|}$ diagonal and fewer than $4^{|T|}$ off-diagonal terms, and
$|T|\ge\vk/4$. So
\[
  \sum_{y\in\fa\cap\sB(Y^m)}\rho_{\bQ}(y)\,|G_m(\theta;y)|^2\le
  \Bigl(\frac{1+\eps_1}{2^{\vk/4}}+\eps_1\Bigr)V_{\bQ}\,
  \frac{\vol(\sB_3)\,x}{|N_{F/\Q}(m)|\,\covol(\fa)} .
\]
Taking expectations, summing over $m\in\cG_\cW$ and using \eqref{nc:eq:majorant},
\eqref{nc:eq:EV} and $\log z=\gamma_1\log x$:
\begin{equation}\label{nc:eq:second}
  \sum_{m\in\cG_\cW}\ \sum_{y\in\fa\cap\sB(Y^m)}W_\cW(y)\,|G_m(\theta;y)|^2\le
  C_3\bigl(2^{1-\vk/4}+\eps_1\bigr)\frac{x}{\sqrt{\gamma_1\log x}},\qquad
  C_3=\frac{2^{|\cG|^2}C_0\vol(\sB_3)}{\covol(\fa)} .
\end{equation}

\emph{Step 4: norms with $\nu_1\notin\cG_\cW$.} Each $\nu$ with $t_R(\nu)\in\fT_9^{\eta_0}$
contributes $|S_\nu(\theta)|/r_*(\nu)\le L_3(\eta_0)$ (Lemma~\ref{nc:lem:identity}(a)). Since
$\fT_9\subseteq\fT_{c_1}$, Lemma~\ref{nc:lem:X} shows that the $\nu$ with
$\nu_1\notin\cG_\cW$ contribute at most
\[
   L_3(\eta_0)\,\frac{C_2}{\sqrt{\gamma_1}}\Bigl(e^{-\vk/4}+\frac1{P_1}\Bigr)
   \frac{x}{\sqrt{\log x}}\qquad\bigl(x\ge\max(Y_0,P_2^{1/\gamma_1},\exp(P_2^2))\bigr).
\]

\emph{Step 5: the order of the choices.} Let $\eps\in(0,1)$ and $\eta_0\in(0,1)$ be
given; $L'$, $L_3(\eta_0)$, $C_2$, $C_3$, $C_4$ are then fixed. Choose, in this order:
\begin{enumerate}[label=\textup{\arabic*.}]
\item $\eps_1\in(0,1)$ so small that, with $Q_1,\sK_1,\gamma_1,Y_0$ given by
Lemma~\ref{nc:lem:R}, $L'C_4C_3\,\eps_1/\sqrt{\gamma_1}\le\eps^2/8$. This is possible
because $\gamma_1\ge c_g/\log(2/\eps_1)$ and $\eps_1\sqrt{\log(2/\eps_1)}\to0$.
\item A window $\cW$: first $P_1\ge5$ with
$L_3(\eta_0)C_2/(\sqrt{\gamma_1}P_1)\le\eps/4$, then $P_2$ so large that the mass $\vk$ of
the window of all primes of $\cP_{\rm pr}$ with norm in $[P_1,P_2]$ satisfies
$L'C_4C_3\,2^{1-\vk/4}/\sqrt{\gamma_1}\le\eps^2/8$ and
$L_3(\eta_0)C_2e^{-\vk/4}/\sqrt{\gamma_1}\le\eps/4$ \textup{(}possible by
\eqref{nc:eq:Ppr}\textup{)}. Choose the sets $\cX_m$, $m\in\cG_\cW$.
\item $Q$ and $\sK$ by \eqref{nc:eq:QK} with the constants \eqref{nc:eq:windowconst}, and
\[
  x_0=\max\bigl(x_1,\ Y_0,\ N_0e^{2gC_\Lambda}Y_0,\ (N_0e^{2gC_\Lambda})^2,\ P_2^{1/\gamma_1},\
  \exp(P_2^2)\bigr).
\]
\end{enumerate}
For $x\ge x_0$ and $\theta\notin\fM_\fa(Q,\sK;R)$, \eqref{nc:eq:CS}, \eqref{nc:eq:first} and
\eqref{nc:eq:second} give
$\Sigma_1\le\bigl(L'C_4C_3(2^{1-\vk/4}+\eps_1)/\sqrt{\gamma_1}\bigr)^{1/2}\sa(x)\le
\frac\eps2\sa(x)$, and Step~4 gives at most $\frac\eps2\sa(x)$ for the remaining $\nu$.
\end{proof}

\begin{remark}\label{nc:rem:Eremarks}
(1) The constants $L'$ and $C_4$ in the first factor do not depend on the window. This
is what reduced representatives achieve: with arbitrary generators the radii $Y^m$
would have to be enlarged by the largest ratio $|\sigma x|/\sqrt{|\rho(m)|}$ over the
window, the orbit count $L'$ would grow with the window, and the choice of the window in
item~2 of Step~5 would be circular. (2) No cancellation is extracted from the sum over
one orbit of $U^1$. As for $\Z[i]$ the cancellation is between the $2^{|T|}$
different orbits of $\Phi^\cO_m$, that is, between different ideals. (3) No asymptotic
count of norms is used; the upper bound \eqref{nc:eq:C4} comes from the sieve.
\end{remark}

\subsection{CM fields}

\begin{corollary}\label{cor:CM}
Let $K$ be a CM field, $F$ its maximal totally real subfield, $g=[F:\Q]$,
$\fa$ a fractional ideal of $K$, and for $\nu\in\cN_\fa$ let
$r(\nu)=\#\Phi_\nu$ and $S_\nu(\theta)=\sum_{d\in\Phi_\nu}e(\ip\theta d)$. For every
$\eps>0$ there are $Q,\sK\ge1$ and $x_0$, depending on $K$, $\fa$ and $\eps$ only, such
that for all radii $R$ with $x=x(R)\ge x_0$ and all $\theta\in\KR\setminus\fM_\fa(Q,\sK;R)$
\[
  \sum_{\substack{\nu\in\cN_\fa\\ \rho(\nu)\le9R_{\sigma_\rho}^2\ \forall\rho}}
  \frac{|S_\nu(\theta)|}{r(\nu)}\ \le\ \eps\,\frac{x}{\sqrt{\log x}},\qquad x(R)=\prod_\rho R_{\sigma_\rho}^2 .
\]
\end{corollary}

\begin{proof}
All places of $F$ are Euclidean ($e=g$, $k=0$), so $\fT_9^{\eta_0}=\fT_9=[0,9]^g$ for
every $\eta_0$, and the condition $t_R(\nu)\in\fT_9$ says $\rho(\nu)\le9R_{\sigma_\rho}^2$
for all $\rho$. A unit $u$ with $u\,\tau u=1$ has $|\sigma u|=1$ at every place, so it is a
root of unity: $U^1=\mu_K$, which acts freely on $\Phi_\nu$, and $r_*(\nu)=r(\nu)/w_K$.
If $d\in\Phi_\nu$ then $|\sigma_\rho d|^2=\rho(\nu)\le9R_{\sigma_\rho}^2$, so
$\Phi_\nu\subseteq\sB(3R)$ and $S^R_\nu=S_\nu$. Apply Theorem~\ref{nc:thm:E} with
$\eta_0=\frac12$ and $\eps/w_K$ in place of $\eps$.
\end{proof}

For $K=\Q(i)$, $\fa=\cO$ and $R_\sigma=\sqrt X/3$ the sum runs over the norms $n\le X$, and
the pairing $\ip\theta d=2\re(\theta d)$ is the pairing of Section~\ref{sec:gauss}
after the substitution $\theta\mapsto\conj\theta/2$; the major arcs correspond up to the
values of the constants. So Corollary~\ref{cor:CM} contains Theorem~\ref{thm:introE},
and likewise the theorem of Section~\ref{sec:eis}.

\section{Effectivity and open questions}\label{sec:open}

\paragraph{Effectivity.} All constants in Theorems~\ref{thm:introE}, \ref{thm:eis}
and~\ref{thm:introgeneral} are effective in principle: the proofs use the fundamental
lemma of sieve theory, the Halberstam--Richert inequality, Hecke's prime ideal theorem
with Gr\"ossencharacters (for the existence of windows of large mass and for Mertens'
theorem in the form \eqref{nc:eq:Ppr}), and elementary lattice-point counting, and none of
these has an ineffective error term in the generality used. For $\Z[i]$ the dependence on
$\eps$ is made explicit after the proof in Section~\ref{sec:gauss}: $Q,K\le\exp(\eps^{-C})$.
For general $K$ the same scheme gives a bound of the same shape with constants depending
on $K$ and $\fa$; we have not written it out.

\paragraph{Rates.} Find the true order of
\[
  \sup_{\theta\notin\fM(Q,K;X)}\ \frac{\sqrt{\log X}}{X}\sum_{n\le X,\ n\in\cN}\frac{|S_n(\theta)|}{r(n)} .
\]
If the phases $e(\ip\theta d)$, $d\in\Phi_n$, behaved like independent random signs up
to the symmetries of $\Phi_n$, then $|S_n(\theta)|/r(n)\approx r(n)^{-1/2}$, and the mean of
$r(n)^{-1/2}$ over $n\in\cN$, $n\le X$, is of the order
$(\log X)^{-(1-2^{-1/2})/2}=(\log X)^{-0.146\ldots}$. Table~\ref{tab:E} is consistent with
this. The method of this paper gives a rate that is a negative power of
$\log\log\log X$, at best.

\paragraph{Shrinking major arcs.} Theorem~\ref{thm:introE} is stated with $Q$ and $K$
fixed. For $\theta$ near $a/q$ the sums $S_n(\theta)$ are governed by the distribution of
$\Phi_n$ modulo $q$ and on the circle (Remark~\ref{ds:rem:Enecessary}); a uniform statement
for $Q$ and $K$ growing slowly with $X$ would describe this transition.

\paragraph{Other weights.} The proof uses the weight $1/r(n)$ (respectively
$1/r_*(\nu)$) through its multiplicativity along the window factorisation. It is natural
to ask for the analogous statement for the full sums $\sum_{n\le X}|S_n(\theta)|$, which
gives more weight to circles with many points, and for the second moment
$\sum_{n\le X}|S_n(\theta)|^2/r(n)$.

\paragraph{Without truncation.} For fields that are not CM, the fibres $\Phi_\nu$ are
infinite and the theorem concerns their parts in the box $\sB(3R)$. The restriction to
types in $\fT_9^{\eta_0}$ keeps the number of orbits of $U^1$ that meet the box bounded in
terms of $\eta_0$; it would be of interest to remove it, or to replace the box by a
smooth weight along the orbits of $U^1$ (Remark~\ref{nc:rem:Eremarks}).

\section{Numerical checks}\label{sec:num}

All computations are in the folder \gdir{arithmetic-rigidity/code/}{arithmetic-rigidity/code/} of the
repository \url{https://github.com/alonamit1729/planar-distance-sets}, with the log files
named below; every number quoted here is printed in one of them. They test the
mechanisms of the proof; they cannot test the asymptotic statement, for the reason
given at the end of this section.

\paragraph{Theorem~\ref{thm:introE}.} Let
$E_1(\theta)=\cN(X)^{-1}\sum_{n\le X}|S_n(\theta)|/r(n)$. Table~\ref{tab:E} is from
\gfile{arithmetic-rigidity/code/D/p6/fibre_sums.py}{D/p6/fibre\_sums.py} (logs \gfile{arithmetic-rigidity/code/D/p6/fibre_sums_1e5.log}{fibre\_sums\_1e5.log}, \gfile{arithmetic-rigidity/code/D/p6/fibre_sums_1e6.log}{\_1e6.log},
\gfile{arithmetic-rigidity/code/D/p6/fibre_sums_1e7.log}{\_1e7.log}); $\theta$ is written as a point $(\re\theta,\im\theta)$. The last
columns give the mean of $|S_n(\theta)|^2/r(n)$ over the $n\le10^7$ with $r(n)=r$: the
value $1$ corresponds to random phases, the value $r$ to no cancellation.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & \multicolumn{3}{c}{$E_1(\theta)$ at $X=$} & \multicolumn{3}{c}{mean of $|S_n|^2/r$ at $r=$}\\
$\theta$ & $10^5$ & $10^6$ & $10^7$ & $16$ & $64$ & $128$\\
\midrule
$(\sqrt2,\sqrt3)$ & $0.238$ & $0.234$ & $0.227$ & $0.99$ & $1.02$ & $1.23$\\
$(\pi,e)$ & $0.245$ & $0.234$ & $0.227$ & $1.00$ & $1.01$ & $0.96$\\
$((\sqrt5-1)/2,0)$ & $0.342$ & $0.332$ & $0.323$ & $1.98$ & $1.93$ & $2.00$\\
$(1/101,0)$ & $0.348$ & $0.330$ & $0.323$ & $1.99$ & $1.91$ & $1.89$\\
$(10/\sqrt X,0)$ & $0.343$ & $0.330$ & $0.323$ & $1.98$ & $1.92$ & $1.79$\\
$(1/\sqrt X,0)$, major & $0.375$ & $0.368$ & $0.363$ & $2.55$ & $4.80$ & $6.96$\\
$(1/3,0)$, major & $0.454$ & $0.452$ & $0.450$ & $4.06$ & $13.1$ & $20.7$\\
$(1/5,2/5)$, major & $0.289$ & $0.288$ & $0.287$ & $1.31$ & $12.5$ & $38.8$\\
\bottomrule
\end{tabular}
\caption{Fibre sums for $\Z[i]$. Off the major arcs each fibre shows square-root
cancellation (the value is $2$ when $\theta$ is fixed by a reflection of the lattice).
On the major arcs $|S_n|^2/r$ grows with $r$.}\label{tab:E}
\end{table}

The mean of $r(n)^{-1/2}$ over the norms up to $10^5,10^6,10^7$ is $0.301$, $0.290$,
$0.282$, and $E_1$ at a generic frequency is about $0.8$ times this. So the $\eps$ of
Theorem~\ref{thm:introE} is about $0.23$ at $X=10^7$, and by the heuristic above it falls
below $0.1$ only when $\log X$ is of the order of $10^4$. An independent computation
(\gdir{arithmetic-rigidity/code/R/p7/}{R/p7/}) reproduced the logs for $X=10^5$ exactly and added tests at $X=10^6$: for
$|\theta|=K/\sqrt X$ the transition to the generic level takes place between $K=1$ and
$K=16$, and Gaussian rationals of height $5,9,25,49$ are visibly major while those of
height $61$ and $101$ are not.

The window mechanism was tested in \gfile{arithmetic-rigidity/code/D/p6/window_check.py}{D/p6/window\_check.py}
(\gfile{arithmetic-rigidity/code/D/p6/window_check.log}{window\_check.log}): for $Y=3\cdot10^5$ and the window parts $m=65,1105,32045$
($r(m)=16,32,64$), the weighted mean $A$ of $|G_m(\theta\conj y)|^2$ over $y$ prime to $m$
with the weight $1/r(N(y))$ satisfies $A\,r(m)=1.00$ to $1.03$ at six minor frequencies,
and equals $4.16$, $8.31$, $16.6$ at $\theta=\frac13$; the window identity was checked on
$400$ random cases (\gfile{arithmetic-rigidity/code/R/p7/audit_tests.py}{R/p7/audit\_tests.py}).

\paragraph{Lemma~\ref{ds:lem:R}.} Table~\ref{tab:R} compares the sifted exponential sums
with the main term of \eqref{ds:eq:smallq}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
$\phi$ & main term of \eqref{ds:eq:smallq} & $Y=10^6$, $z=40$ & $Y=4\cdot10^6$, $z=100$\\
\midrule
$(1/2,0)$, $(1/3,0)$, $(1/7,0)$ & $0$ & $\le0.0001$ & $\le0.0005$\\
$(1/5,2/5)$ & $1/4$ & $0.2500$ & $0.2500$\\
$(1/5,0)$ & $1/16$ & $0.0626$ & $0.0625$\\
$(1/13,5/13)$ & $1/12$ & $0.0833$ & $0.0833$\\
$(1/13,0)$ & $1/144$ & $0.0067$ & $0.0069$\\
$(\sqrt2,\sqrt3)$ & $0$ & $0.0002$ & $0.0004$\\
$(\frac12/\sqrt Y,0)$ & $|J_1(\pi)|/(\pi/2)=0.181$ & $0.1812$ & $0.1809$\\
\bottomrule
\end{tabular}
\caption{Lemma~\ref{ds:lem:R}: the ratio
$|\sum\rho_{\cQ}(y)e(\ip\phi y)|/\sum\rho_{\cQ}(y)$ for $\cQ$ the set of all split primes
below $z$ (\gfile{arithmetic-rigidity/code/D/p6/rough_sums.py}{D/p6/rough\_sums.py}, \gfile{arithmetic-rigidity/code/D/p6/rough_sums.log}{rough\_sums.log}).}\label{tab:R}
\end{table}

\paragraph{Further checks} (\gfile{arithmetic-rigidity/code/R/phase9/checks.py}{R/phase9/checks.py},
\gfile{arithmetic-rigidity/code/R/phase9/eisenstein_checks.py}{R/phase9/eisenstein\_checks.py}, logs of the same names).
\begin{itemize}[leftmargin=2em]
\item $\sup_{x>0}\sqrt x\,|J_1(x)|=0.8250$, attained near $x=2.17$; this is the bound used
in the proof of Lemma~\ref{ds:lem:R}.
\item For $\theta=1/(1-2i)$ the ratio $S_n(\theta)/r(n)$ equals $\frac38$ for $5\,\|\,n$ and
$\frac7{12}$ for $5^2\,\|\,n$ (means over the $n\le2\cdot10^5$ with $r(n)\ge64$:
$0.375000$ and $0.583333$), in agreement with Remark~\ref{ds:rem:Enecessary}.
\item For $\Z[\omega]$ (\gfile{arithmetic-rigidity/code/D/p7/cm_fibres.py}{D/p7/cm\_fibres.py}, log \gfile{arithmetic-rigidity/code/D/p7/cm_fibres_3_1e6.log}{cm\_fibres\_3\_1e6.log},
$X=10^6$): at a generic frequency the mean of $|S_n|^2/r(n)$ is $0.98$ and $0.96$ at
$r=24$ and $48$. Further, $r(n)=6\prod_{p\ \mathrm{split}}(v_p(n)+1)$ for all $23878$
norms up to $1.2\cdot10^5$; the identity $S_n(\theta)=\frac16\sum_{y\in\Phi_{n_2}}S_{n_1}(\theta\conj y)$
holds to $10^{-11}$ in $300$ random cases; and for $\cQ$ the set of split primes below
$40$ and $Y=3\cdot10^5$ the ratio $|\sum\rho_{\cQ}(y)e(\ip\phi y)|/\sum\rho_{\cQ}(y)$ is
$0.1667$ at $\phi=a/(3+\omega)$, $0.0278$ at $a/7$, $0.0833$ at $a/(4+\omega)$, at most
$0.0001$ at $a/\sqrt{-3}$ and $a/2$, and $0.0009$ at a generic point, where
$a=2/\sqrt{-3}$; the predictions of the analogue of \eqref{ds:eq:smallq} are $\frac16$,
$\frac1{36}$, $\frac1{12}$, $0$, $0$, $0$.
\end{itemize}

\section*{AI Provenance}
\addcontentsline{toc}{section}{AI Provenance}

The results and proofs in this paper were found by Claude Fable~5.2 (Anthropic), working
in sessions directed by the author, in the work for the first version \cite{amit-ar-v1} of \cite{amit-ar}, where they
first appeared in a less general form. This paper was
assembled from that text, made self-contained and edited by Claude Opus~5.5; the
literature search in Section~\ref{sec:intro} was done in the same way. The numerical
checks of Section~\ref{sec:num} were written and run by Claude sessions; some were
repeated by an independent session.

The deduction of Theorem~\ref{thm:introgeneral} was formalised in Lean~4 with Mathlib
(folder \gdir{arithmetic-rigidity/lean/}{arithmetic-rigidity/lean/} of the repository above, theorem
\texttt{PartIV.Asm4.theoremE}), from classical results stated as hypotheses (Hecke's
theorems on $L$-functions of Gr\"ossencharacters and their consequences); the
statements of these hypotheses were checked against the literature. The formal
statements follow the text of \cite{amit-ar-v1}; no theorem of it was changed here. The mathematics has not been checked by a human referee.


\begin{thebibliography}{99}
\bibitem{amit-ar} A.~Amit, \emph{Arithmetic rigidity of planar sets with few distinct distances}, Hexagon 2612.04304 (2026), \url{https://hexagonmath.org/2612.04304}.

\bibitem{amit-ar-v1} A.~Amit, \emph{Arithmetic rigidity of planar sets with few distinct
distances}, first version, Hexagon 2612.04304v1, 19 December 2026,
\url{https://hexagonmath.org/2612.04304v1}.

\bibitem{bdk} N.~L.~Bassily, J.-M.~De~Koninck and I.~K\'atai, \emph{On a theorem of Daboussi related to the set of Gaussian integers}, Math. Pannon. 14 (2003), no.~2, 267--272.

\bibitem{bernays} P.~Bernays, \emph{\"Uber die Darstellung von positiven, ganzen Zahlen
durch die primitiven, bin\"aren quadratischen Formen einer nicht-quadratischen
Diskriminante}, Dissertation, G\"ottingen, 1912.

\bibitem{bsz} J.~Bourgain, P.~Sarnak and T.~Ziegler, \emph{Disjointness of Moebius from
horocycle flows}, in: From Fourier Analysis and Number Theory to Radon Transforms and
Geometry, Dev. Math. 28, Springer, 2013, 67--83.

\bibitem{dias} D.~Dias, \emph{The angular distribution of integral ideal numbers with a fixed norm in quadratic extensions}, arXiv:1404.6271 (2014).

\bibitem{erdos-hall} P.~Erd\H{o}s and R.~R.~Hall, \emph{On the angular distribution of
Gaussian integers with fixed norm}, Discrete Math. 200 (1999), 87--94.

\bibitem{fkm} N.~Frantzikinakis, O.~Klurman and J.~Moreira, \emph{Partition regularity of generalized Pythagorean pairs}, arXiv:2407.08360 (2024).

\bibitem{fkw} L.~Fainsilber, P.~Kurlberg and B.~Wennberg, \emph{Lattice points on circles
and discrete velocity models for the Boltzmann equation}, SIAM J. Math. Anal. 37 (2006),
1903--1922. arXiv:math/0405171.

\bibitem{hall-tenenbaum} R.~R.~Hall and G.~Tenenbaum, \emph{Divisors}, Cambridge Tracts in
Mathematics 90, Cambridge University Press, 1988.

\bibitem{hecke} E.~Hecke, \emph{Eine neue Art von Zetafunktionen und ihre Beziehungen
zur Verteilung der Primzahlen}, I: Math. Z. 1 (1918), 357--376; II: Math. Z. 6 (1920),
11--51.

\bibitem{hooley} C.~Hooley, \emph{On an almost-pure sieve}, Acta Arith. 66 (1994),
359--368. (Source of the method of Lemmas~\ref{cm:lem:comb} and \ref{cm:lem:mainterms};
the proofs there are self-contained.)

\bibitem{iwaniec-kowalski} H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloquium Publications 53, 2004.

\bibitem{katai} I.~K\'atai, \emph{A remark on a theorem of H.~Daboussi}, Acta Math.
Hungar. 47 (1986), 223--225.

\bibitem{katai-kornyei} I.~K\'atai and I.~K\"ornyei, \emph{On the distribution of lattice
points on circles}, Ann. Univ. Sci. Budapest. E\"otv\"os Sect. Math. 19 (1976), 87--91.

\bibitem{landau} E.~Landau, \emph{\"Uber die Einteilung der positiven ganzen Zahlen in
vier Klassen nach der Mindestzahl der zu ihrer additiven Zusammensetzung erforderlichen
Quadrate}, Arch. Math. Phys. (3) 13 (1908), 305--312.

\bibitem{lang-ant} S.~Lang, \emph{Algebraic Number Theory}, 2nd edition, Springer, 1994.

\bibitem{lll} A.~K.~Lenstra, H.~W.~Lenstra and L.~Lov\'asz, \emph{Factoring polynomials
with rational coefficients}, Math. Ann. 261 (1982), 515--534.

\bibitem{moree-osburn} P.~Moree and R.~Osburn, \emph{Two-dimensional lattices with few
distances}, Enseign. Math. (2) 52 (2006), 361--380. arXiv:math/0604163.

\bibitem{neukirch} J.~Neukirch, \emph{Algebraic Number Theory}, Springer, 1999.

\bibitem{rosen} M.~Rosen, \emph{A generalization of Mertens' theorem}, J. Ramanujan
Math. Soc. 14 (1999), 1--19.

\bibitem{sun} W.~Sun, \emph{Sarnak's conjecture for nilsequences on arbitrary number fields and applications}, Adv. Math. 415 (2023), 108883.
\end{thebibliography}
\end{document}